%% file: paper.tex
\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{629a660a814c86d5d69a37bc6c76d949bd4ee3c515283974d294a1b6f889e8c7}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Ftwo}{\mathbb F_2}
\newcommand{\pmone}{\{\pm1\}}
\newcommand{\nset}[1]{[#1]}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\ind}[1]{[\,#1\,]}
\newcommand{\one}{\mathbf 1}
\newcommand{\mean}[1]{\bar{#1}}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\minrank}{minrank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\val}{val}
\newcommand{\Hf}{H_{\mathrm f}}
\newcommand{\compl}[1]{\overline{#1}}
\newcommand{\spow}[2]{#1^{\boxtimes #2}}
\newcommand{\bit}[1]{\hat{#1}}
\newcommand{\cbeta}[2]{\beta_{#1}(#2)}
\newcommand{\Phibar}{\overline{\Phi}}
\newcommand{\gam}[1]{\gamma_{#1}}
\newcommand{\Pn}[1]{\mathbb P_{#1}}
\newcommand{\comm}[3]{[#1;#2,#3]}

\DeclareMathOperator{\TW}{TW}
\DeclareMathOperator{\lc}{lc}
\DeclareMathOperator{\Row}{Row}
\DeclareMathOperator{\Col}{Col}
\DeclareMathOperator{\Cell}{Cell}

\title{Fractional Haemers bounds for XOR game graphs and their complements via shared flags}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Fractional Haemers bounds for XOR game graphs via shared flags}

\hypersetup{
  pdftitle={Fractional Haemers bounds for XOR game graphs and their complements via shared flags},
  pdfauthor={Yifeng Li},
  pdfsubject={We study the conflict graph G\_D of the XOR game of a sign matrix D and its complement. For the inner-product game on F\_2\textasciicircum h x F\_2\textasciicircum h, h >= 1, write G\_h for the conflict graph, H\_h for its complement and beta\_h = 1/4 + arcsin(1/(h+1))/(2 pi). Over every field F of characteristic two we prove Theta(H\_h) <= H\_f(H\_h;F) <= 1/beta\_h, together with alpha(H\_h) = 2, 4/(1+2\textasciicircum(-h/2)) <= theta(H\_h) and 2\textasciicircum(2h+1) beta\_h <= H\_f(G\_h;F), and H\_f(H\_h;F) < theta(H\_h) for h >= 8. The construction uses tensor powers of bases adapted to complementary flags. The same restricted tensor matrices give a lower bound for fitting rank and an upper bound for the fractional Haemers number, according to which matrix is prescribed: a block matrix with invertible diagonal blocks, whose index i carries in every colour c a flag pair (P\_i\textasciicircum c,Q\_i\textasciicircum c) on levels J\_c subset of \{1,...,n\_c-1\} with n\_c >= 2 and whose nonzero blocks M\_ij, i < j, occur only where P\_j\textasciicircum c(a) = Q\_i\textasciicircum c(a') for some colour c and a,a' in J\_c, has rank at least the total block size times the product over c of the probabilities beta\_\{n\_c\}(J\_c) that the centred partial sums of n\_c independent standard normal variables are positive at all levels in J\_c. In the opposite direction we prove over every field that a matrix supported on conflicts of G\_D, with invertible principal submatrices on the fibres of its labelling, has rank at least 7/24 of its order. With a signed form of this bound and an upper bound on theta(G\_h) we obtain theta(G\_h) < H\_f(G\_h;F) for every field F and h >= 4. All numbered statements are formally verified in Lean 4.},
  pdfkeywords={Haemers bound, fractional Haemers number, Lovász number, Shannon capacity, minrank, XOR games, flag subspaces, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
We study the conflict graph $G_D$ of the XOR game of a sign matrix $D$ and its complement. For the
inner-product game on $\Ftwo^h\times\Ftwo^h$, $h\ge1$, write $G_h$ for the conflict graph, $H_h$ for
its complement and $\beta_h=1/4+\arcsin(1/(h+1))/(2\pi)$. Over every field $F$ of characteristic
two we prove
\[
\Theta(H_h)\le\Hf(H_h;F)\le\beta_h^{-1},
\]
together with $\alpha(H_h)=2$, $4/(1+2^{-h/2})\le\vartheta(H_h)$ and $2^{2h+1}\beta_h\le\Hf(G_h;F)$,
and $\Hf(H_h;F)<\vartheta(H_h)$ for $h\ge8$. The construction uses tensor powers
of bases adapted to complementary flags. The same restricted tensor matrices give a lower bound
for fitting rank and an upper bound for the fractional Haemers number, according to which matrix
is prescribed: a block matrix with invertible diagonal blocks, whose index $i$ carries in every
colour $c$ a flag pair $(P^c_i,Q^c_i)$ on levels $J_c\subseteq\{1,\dots,n_c-1\}$ with $n_c\ge2$ and
whose nonzero blocks $M_{ij}$, $i<j$, occur only where $P^c_j(a)=Q^c_i(a')$ for some colour $c$ and
$a,a'\in J_c$, has rank at least the total block size times the product over $c$ of
the probabilities $\cbeta{n_c}{J_c}$ that the centred partial sums of $n_c$ independent standard
normal variables are positive at all levels in $J_c$. In the opposite direction we prove over
every field that a matrix supported on conflicts of $G_D$, with invertible principal submatrices on
the fibres of its labelling, has rank at least $7/24$ of its order. With a signed form of this bound and an upper bound on
$\vartheta(G_h)$ we obtain $\vartheta(G_h)<\Hf(G_h;F)$ for every field $F$ and $h\ge4$. All
numbered statements are formally verified in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

\input{sections/intro}

\section{Graphs and rank parameters}\label{sec:defs}

\input{sections/defs}

\section{The rank of a matrix supported on conflicts}\label{sec:signs}

\input{sections/signs}

\section{Shared flags and a rank bound}\label{sec:flags}

\input{sections/flags}

\section{Complete flags, central levels and a plane angle}\label{sec:bridge}

\input{sections/bridge}

\section{Applications to inner-product games}\label{sec:inner}

\input{sections/inner}

\section{A Lovász certificate and the capacity separation}\label{sec:theta}

\input{sections/theta}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. The rows refer to batch \texttt{B0114} of \cite{clarelab2026math} at commit
\texttt{\StrLeft{\rev}{8}}, to the Lake project \texttt{papers/P0043/lean} of \cite{li2026math},
which restates the results \texttt{R0268}, \texttt{R0269} and \texttt{R0267} of the batch and proves
the further declarations named with a path \texttt{P0043/...}, and,
where indicated, to Mathlib.
A path such as \texttt{B0114/Statements/Main.lean} denotes the file
\path{batches/B0114/B0114/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\rev}}, the commit of the tag
\texttt{B0114}, and the names in it are relative to the namespace \texttt{B0114}. A path such as
\texttt{P0043/Theorems.lean} denotes the file \path{papers/P0043/lean/P0043/Theorems.lean} of
\cite{li2026math}, and the names in it are relative to the namespace \texttt{P0043}. A path such as
\path{Mathlib/Combinatorics/SimpleGraph/Clique.lean} denotes that file of Mathlib at the commit
\texttt{fc4f59e5} recorded in \path{papers/P0043/lean/lake-manifest.json}, and the names in it
are full names.

\input{leanmap}

\end{document}

%% file: sections/intro.tex

In the XOR game of a sign matrix $D\colon R\times S\to\pmone$ a referee sends inputs $r\in R$ and
$s\in S$ to two players, who answer $a,b\in\pmone$ and win if $ab=D(r,s)$. At one pair of inputs
there are two winning answer pairs, $(1,D(r,s))$ and $(-1,-D(r,s))$, and they conflict: the first
player sees the same input and answers differently. The conflict graph $G_D$ (\cref{def:conflict})
has the winning quadruples $(r,s,a,b)$ as vertices and joins two of them if they share $r$ and
differ in $a$ or share $s$ and differ in $b$. In the complement $\compl{G_D}$ an independent set is
a set of pairwise conflicting vertices. For every sign matrix with nonempty input sets the
complement has independence number two (\cref{prop:alpha-two}), and we seek upper bounds on its
Shannon capacity (\cref{def:capacity}) strictly below the Lovász number.

Lovász proves that the Shannon capacity is at most his number $\vartheta(G)$
\cite[Theorem~1, p.~2]{Lovasz1979}. The fractional Haemers number $\Hf(G;F)$
(\cref{def:representation}) bounds it as well:
$\Theta(G)\le\Hf(G;F)\le\minrank_F(G)$ for every field $F$ (\cref{cor:capacity-haemers}). For the circulant $\mathrm{Ci}_8(1,2)$, the complement of the
exclusivity graph of the eight events of the CHSH inequality, Cabello shows that if its Shannon
capacity equalled its Lovász number, then the global exclusivity principle applied to infinitely
many copies would single out Tsirelson's bound \cite[Observation~2, pp.~3--4]{Cabello2012}. Sainz
et al.\ derive $\Theta(\mathrm{NO}_{\mathrm{PR}})\le4(2-\sqrt2)$ for the non-orthogonality graph
$\mathrm{NO}_{\mathrm{PR}}$ of the PR box, note that this bound coincides with
$\vartheta(\mathrm{NO}_{\mathrm{PR}})$, state that to their knowledge it is not known whether
$\Theta(\mathrm{NO}_{\mathrm{PR}})$ attains it, and, for boxes each of whose events has probability $0$ or a fixed $c>0$, express the
critical purity level through the Shannon capacity of the non-orthogonality graph of the box, so
that bounds on either give bounds on the other \cite[p.~15]{SainzEtAl2013}.

We study the inner-product games, the XOR games of $\chi_h(r,s)=(-1)^{r\cdot s}$ on
$\Ftwo^h\times\Ftwo^h$; for $h=1$ this is the sign matrix of the CHSH game. Let $G_h$ be the conflict
graph of $\chi_h$ and $H_h=\compl{G_h}$ (\cref{def:conflict}).

\begin{theorem}\label{thm:inner-product}
Let $h\ge1$ be an integer and
\[
\beta_h=\frac14+\frac{\arcsin(1/(h+1))}{2\pi}.
\]
For every field $F$ of characteristic two:
\begin{enumerate}[label=(\roman*)]
\item $\Theta(H_h)\le\Hf(H_h;F)$;
\item $\Hf(H_h;F)\le\beta_h^{-1}$;
\item $2^{2h+1}\beta_h\le\Hf(G_h;F)$;
\item $\alpha(H_h)=2$;
\item $4/(1+2^{-h/2})\le\vartheta(H_h)$;
\item if $h\ge8$, then $\Hf(H_h;F)<\vartheta(H_h)$;
\item $2\le\Theta(H_h)\le\beta_h^{-1}<4$;
\item if $h\ge8$, then $\Theta(H_h)<\vartheta(H_h)$.
\end{enumerate}
\end{theorem}

Part~(i) is the case $G=H_h$ of \cref{cor:capacity-haemers}, and parts~(vii) and~(viii) follow
from (i), (ii), (iv) and~(vi) with $F=\Ftwo$, $\alpha\le\Theta$ and $\beta_h>1/4$. For $h\ge3$ part~(iii) is weaker
than the bound $7\cdot2^{2h+1}/24\le\Hf(G_h;F)$ of \cref{cor:inner-haemers}, which holds over every
field.

The graph $H_1$ is isomorphic to $\mathrm{Ci}_8(1,2)$, and $12^{1/3}\le\Theta(H_h)$ for every
$h\ge1$ (\cref{prop:capacity-lower}). At $h=1$, where $\beta_1=1/3$ and
$4/(1+2^{-1/2})=4(2-\sqrt2)$, \cref{thm:inner-product} gives $\Theta(H_1)\le\Hf(H_1;F)\le3$ in
characteristic two and $\vartheta(H_1)\ge4(2-\sqrt2)$.

\paragraph{Comparison with earlier separations.} Bukh and Cox prove that for every field $F$ of
nonzero characteristic there is an explicit graph $G=G(F)$ with
$\Hf(G;F)<\min\{H(G;F'),\vartheta(G)\}$ for every field $F'$, where $H(G;F')$ is Haemers' bound over
$F'$ \cite[Theorem~2, p.~2]{BukhCox2019}, and they note that their construction gives
$\Hf(G;F)<\varepsilon\,\vartheta(G)$ for every $\varepsilon>0$ \cite[Section~6, p.~16]{BukhCox2019}.
\Cref{thm:inner-product} compares $\Hf$ with $\vartheta$ on the complements $H_h$ of the
inner-product game graphs, a family with independence number two: it gives a direct matrix
certificate for the lower bound on $\vartheta(H_h)$ and fractional representations in
characteristic two that give $\Hf(H_h;F)<\vartheta(H_h)$ from $h=8$ on. For the game graphs
themselves Ramanathan et al.\ prove $\Theta(G)=\alpha(G)$ when the inputs are uniform and the
condition of their Corollary~2 holds \cite[Theorem~3, p.~4]{RamanathanKayMurtaHorodecki2014};
\cref{thm:inner-product} concerns the complements.

\paragraph{Shared flags.} The bound~(ii) and a rank inequality for block matrices come from one
construction. Let $F$ be a field and $M$ a block matrix with invertible diagonal blocks $M_{ii}$ of
sizes $b_i$, $i<m$. For
every $i$ and every colour $c<p$ let $(P^c_i,Q^c_i)$ be a flag pair on a set
$J_c\subseteq\{1,\dots,n_c-1\}$, where $n_c\ge2$ (\cref{def:flag-pair}): for $a\in J_c$ the
subspaces $P^c_i(a)$ and $Q^c_i(a)$ of $F^{n_c}$ are complementary of dimensions $a$ and $n_c-a$,
$P^c_i$ increases and $Q^c_i$ decreases in $a$. \Cref{thm:flag-chain}(1) states that if every
nonzero block $M_{ij}$ with $i<j$ has a colour $c$ and $a,a'\in J_c$ with $P^c_j(a)=Q^c_i(a')$, then
\[
\Bigl(\prod_{c<p}\cbeta{n_c}{J_c}\Bigr)\sum_{i<m}b_i\le\rank M,
\]
where $\cbeta nJ$ is the probability that the centred partial sums $\sum_{l<a}(Z_l-\mean Z)$ of
$n$ independent standard normal variables are positive for all $a\in J$
(\cref{def:centred-sum}); the blocks below the diagonal are free. \Cref{thm:flag-chain}(1) is
proved with Kronecker powers of bases adapted to the flag pairs, restricted to the threshold words
(\cref{def:threshold-words}), whose proportion for every $\varepsilon>0$ exceeds
$\cbeta nJ-\varepsilon$ for all large $\ell$ by the central limit theorem.
\Cref{thm:flag-chain}(2) and~(3) evaluate the constant: $\cbeta n{\{1,\dots,n-1\}}=1/n$ for $n\ge2$, and
$\cbeta n{J_\delta}\ge(3/4)\Phibar(4\delta^{-3/2})$ on the central levels $J_\delta$ of every
$n\ge2$, for $0<\delta<1/2$. Part~(3) is trivially true when $J_\delta=\emptyset$, as for $n=3$ and
every $\delta>1/3$, since $\cbeta n\emptyset=1$ for every $n$.

The same restricted tensor matrices give a lower bound for fitting rank and an upper bound for the
fractional Haemers number, according to which matrix is prescribed. When instead the distinct
non-adjacent vertices $u,v$ of a graph $G$ carry flag pairs with $P_v(a)=Q_u(a')$ for some $a,a'\in J$, the change-of-basis blocks restricted to the threshold words form a representation of $G$ that factors through all words, and
$\Hf(G;F)\le1/\cbeta nJ$ whenever $\cbeta nJ>0$ (\cref{prop:shared-flags}(c)). In
characteristic two the vertices of $H_h$ carry such flag pairs in $F^{h+2}$ on the levels
$\{1,h+1\}$, given by a point and a hyperplane for each vertex, and
$\cbeta{h+2}{\{1,h+1\}}=\beta_h$ because the two centred sums have correlation $1/(h+1)$
(\cref{lem:sheppard}); this is~(ii).

\paragraph{Block fitting on conflict graphs.} In the opposite direction, \cref{thm:sign-matrix}
holds over every field and for every sign matrix. For a finite set $K$ and a map
$\lambda\colon K\to V(G_D)$, let $M\in F^{K\times K}$ have an invertible principal submatrix on every
fibre $\lambda^{-1}(v)$ and $M_{kk'}=0$ whenever $\lambda(k)\ne\lambda(k')$ do not conflict; then
$7\card K\le24\rank M$. The cases of $\lambda$ a bijection and of $\lambda$ the projection
$V(G_D)\times\nset d\to V(G_D)$, with $\card{V(G_D)}=2\card R\card S$, give
$7\card R\card S\le12\minrank_F(G_D)$ and $7\card R\card S/12\le\Hf(G_D;F)$. Bukh and Cox show that
$\Hf(G;F)$ is also the infimum of $\rank M/r$ over block matrices with blocks of arbitrary positive sizes
whose diagonal blocks all have rank at least $r$ and whose blocks on non-edges vanish
\cite[Proposition~7, p.~4]{BukhCox2019}; \cref{thm:sign-matrix} bounds $\rank M$ from below by a
multiple of the total fibre size $\card K$, including when some fibres are empty. The proof factors
$M$ through its rank and looks at three consecutive classes of vertices with given signs, with
blocks $A$ from the third class to the middle one, $B$ from the middle class to the first and $C$
from the third class to the first. A zero-product estimate bounds the rank of the defect $AB-C$ by
$\rank M$ minus the size of the middle class. A double commutator with diagonal matrices of
indeterminates annihilates $C$ and turns $AB$ into a product $XY$ of the commutators of $A$ and $B$
with $\rank XY\le4\rank(AB-C)$; each commutator has rank at least that of its block.
Two applications of Sylvester's inequality bound the ranks of $A$ and $B$ from below, and a third
bounds the rank of the product from below; with the defect bound they weight the middle class by
$5$ against $6\rank M$, and the four cyclic choices of the middle class give $7/24$.
The indeterminates are specialised only to $0$ and $1$ (\cref{lem:generic}), so no assumption on the size of $F$ is needed.

On $G_h$ the two parameters compare the other way. \Cref{prop:theta-lower}(b) gives
$\alpha(G_h)\le\vartheta(G_h)\le2^{2h+1}(1+2^{-h/2})/4$ for every $h$ and
$\vartheta(G_h)<\Hf(G_h;F)$ for every field $F$ and every $h\ge4$; the cases $h=4,5$ use the signed rank
bound of \cref{cor:switched}.

\paragraph{Outline.} \Cref{sec:defs} fixes the graphs and the parameters and proves $\Theta\le\Hf$
and the product inequality for a graph and its complement. \Cref{sec:signs} proves
\cref{thm:sign-matrix} and \cref{cor:switched}. \Cref{sec:flags} proves
\cref{prop:shared-flags}(a) and~(b), \cref{cor:one-letter} and \cref{prop:cyclic-flags}, and
\cref{sec:bridge} proves \cref{thm:flag-chain} and \cref{prop:shared-flags}(c) and~(d).
\Cref{sec:inner} proves \cref{thm:inner-product}(i)--(iii), \cref{cor:inner-words} and
\cref{cor:inner-haemers}; \cref{sec:theta} proves \cref{prop:alpha-two}, \cref{prop:theta-lower},
\cref{thm:inner-product}(iv)--(viii) and \cref{prop:capacity-lower}.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0114}{\texttt{B0114}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where parts (i) to (vi) of \cref{thm:inner-product} are the
result \texttt{R0268}, \cref{thm:flag-chain} is \texttt{R0269} and \cref{thm:sign-matrix} is
\texttt{R0267} with $\card{V(G_D)}$ written as $2\card R\card S$, and in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0043/lean}{\texttt{papers/P0043/lean}} of
\cite{li2026math}. \Cref{app:lean} lists the declarations of every numbered statement.

%% file: sections/defs.tex

\subsection{Conflict graphs}\label{sec:conflict}

$\N$ contains $0$, $\nset n=\{0,\dots,n-1\}$, and $a\tm b=\max(a-b,0)$ for $a,b\in\N$. In $\R$,
$x/0=0$; $x^y=\exp(y\log x)$ for $x>0$, $0^0=1$ and $0^y=0$ for real $y\ne0$; and the supremum
(infimum) of a family that is empty or not bounded above (below) is $0$. $\ind P$ is $1$ if $P$
holds and $0$ otherwise. For a field $F$, sets $m,n$ with $n$ finite and $X\in F^{m\times n}$,
$\rank X$ is the dimension of the span of the columns of $X$; $X[e,f]=(X_{e(i),f(j)})_{i,j}$ for
maps $e$ into $m$ and $f$ into $n$, and $X^f=(f(X_{ij}))$ for a ring homomorphism $f$. A block
matrix with block sizes $b\colon\nset m\to\N$ has rows and columns indexed by the pairs
$\langle i,x\rangle$ with $x\in\nset{b_i}$; its block $M_{ij}$ is
$(M_{\langle i,x\rangle,\langle j,y\rangle})_{x,y}$, and $M_{ij}\ne0$ means that some entry of
$M_{ij}$ is nonzero. $\gam n$ is the standard Gaussian measure on $\R^n$, and
$\Phibar(z)=\gam1((z,\infty))$. A graph on $V=V(G)$ is a symmetric irreflexive relation
$u\sim_Gv$; its complement $\compl G$ has $u\sim_{\compl G}v$ if and only if $u\ne v$ and not
$u\sim_Gv$.

\begin{definition}\label{def:conflict}
Let $R$ and $S$ be finite sets and $D\colon R\times S\to\pmone$ a \emph{sign matrix}, where
$\pmone=\Z^\times$.
\begin{enumerate}[label=(\alph*)]
\item A \emph{vertex} of $D$ is a quadruple $v=(r_v,s_v,a_v,b_v)\in R\times S\times\pmone\times\pmone$
with $a_vb_v=D(r_v,s_v)$.
\item Vertices $v,w$ \emph{conflict} if $r_v=r_w$ and $a_v\ne a_w$, or $s_v=s_w$ and $b_v\ne b_w$.
\item The \emph{conflict graph} $G_D$ is the graph on the vertices of $D$ with $v\sim w$ if and only
if $v$ and $w$ conflict.
\item For $h\in\N$, $\chi_h(r,s)=(-1)^{\val(r\cdot s)}$ on $\Ftwo^h\times\Ftwo^h$, where $\Ftwo=\Z/2$,
$r\cdot s=\sum_{i\in\nset h}r_is_i$ and $\val(x)\in\{0,1\}$ is the representative of $x$; we write
$(-1)^{r\cdot s}$, $G_h=G_{\chi_h}$ and $H_h=\compl{G_h}$.
\end{enumerate}
\end{definition}

The labels $r,s$ are the two inputs and $a,b$ the two answers of the XOR game of $D$. With inputs
from arbitrary finite sets this is the game graph of Chailloux, Mančinska, Scarpa and Severini
\cite[Definition~3, p.~4]{ChaillouxMancinskaScarpaSeverini2014} for the predicate $ab=D(r,s)$,
defined there for games with uniformly distributed inputs; they say it is inspired by a
construction that Cabello, Severini and Winter used for the CHSH game
\cite{CabelloSeveriniWinter2014}. For square $D$, Ramanathan, Kay, Murta and Horodecki define it
with the labels $(r,s,a)$ \cite[Definition~1, p.~2]{RamanathanKayMurtaHorodecki2014}. A vertex is
determined by $(r_v,s_v,a_v)$, since $b_v=a_vD(r_v,s_v)$, and every triple arises; hence
$\card{V(G_D)}=2\card R\card S$ and $\card{V(G_h)}=2^{2h+1}$. The two vertices $(r,s,1,D(r,s))$ and
$(r,s,-1,-D(r,s))$ of a cell $(r,s)$ conflict.

\subsection{Fitting matrices and representations}\label{sec:representations}

Let $G$ be a graph on a finite set $V$ and $F$ a field.

\begin{definition}\label{def:minrank}
$\minrank_F(G)$ is the least $n\in\N$ such that some $M\in F^{V\times V}$ with $M_{vv}\ne0$ for all
$v$ and $M_{uv}=0$ for all distinct non-adjacent $u,v$ has $\rank M=n$.
\end{definition}

The identity matrix qualifies; these are the matrices fitting $G$ in the sense of Haemers
\cite{Haemers1979}.

\begin{definition}\label{def:representation}
For $d\in\N$, a \emph{$d$-representation} of $G$ over $F$ is an $M\in F^{(V\times\nset
d)\times(V\times\nset d)}$ with $M_{(v,i),(v,j)}=\ind{i=j}$ for all $v,i,j$ and
$M_{(u,i),(v,j)}=0$ for all distinct non-adjacent $u,v$ and all $i,j$. The \emph{fractional Haemers
number} is the infimum in $\R$
\[
\Hf(G;F)=\inf\{\rank M/d: d\ge1,\ M\text{ a $d$-representation of $G$ over $F$}\}.
\]
\end{definition}

The identity on $V\times\nset1$ is a $1$-representation, and all members are nonnegative; so
$0\le\Hf(G;F)\le\rank M/d$ for every $d$-representation $M$ with $d\ge1$. For $d\ge1$ these are
the $d$-representations and the fractional Haemers number of Bukh and Cox
\cite[Section~2, p.~3]{BukhCox2019}.

\begin{definition}\label{def:capacity}
Let $G$ be a graph on a finite set $V$. The \emph{independence number} $\alpha(G)$ is the largest
size of a set of pairwise non-adjacent vertices. For $k\in\N$ the \emph{strong power} $\spow Gk$ is
the graph on $V^{\nset k}$ with $x\sim y$ if and only if $x\ne y$ and, for every $t\in\nset k$,
$x_t=y_t$ or $x_t\sim_Gy_t$. The \emph{Shannon capacity} is
$\Theta(G)=\sup_{k\in\N}\alpha(\spow G{(k+1)})^{1/(k+1)}$ in $\R$.
\end{definition}

\begin{definition}\label{def:theta}
Let $G$ be a graph on a finite set $V$. $B\in\R^{V\times V}$ is \emph{positive semidefinite} if it is
symmetric and $\sum_{i,j}x_iB_{ij}x_j\ge0$ for all $x\in\R^V$. The \emph{Lovász number} is the
supremum in $\R$
\[
\vartheta(G)=\sup\Bigl\{\sum_{i,j\in V}B_{ij}: B\text{ positive semidefinite},\ \tr B=1,\
B_{ij}=0\text{ whenever }i\sim_Gj\Bigr\}.
\]
\end{definition}

Lovász defines $\vartheta(G)$ through orthonormal representations and proves that it equals the
maximum of $\sum_{i,j}B_{ij}$ over the matrices $B$ of this set
\cite[Theorem~4, p.~3]{Lovasz1979}.

\subsection{Two general bounds}\label{sec:rank-facts}

\begin{corollary}\label{cor:capacity-haemers}
For every graph $G$ on a finite set and every field $F$, $\Theta(G)\le\Hf(G;F)\le\minrank_F(G)$.
\end{corollary}

Bukh and Cox state this inequality for every field, with $\Hf(G;F)$ at most the Haemers bound,
attribute its first proof to Blasiak and note that the parameter appeared earlier in Section~2.2 of
her thesis \cite{Blasiak2013} \cite[Theorem~1 and p.~1]{BukhCox2019}.

\begin{proof}
Let $M=WU$ be a rank factorisation of a $d$-representation with $r=\rank M$ columns of $W$, let
$k\in\N$ and let $s$ be an independent set of $\spow Gk$ of size $\alpha(\spow Gk)$; the matrix
$T_{x,y}=\prod_{t\in\nset k}M_{x_t,y_t}$ on $(V\times\nset d)^{\nset k}$ equals
$W^{\otimes k}U^{\otimes k}$, so $\rank T\le r^k$, and on the indices $((z_t,i_t))_t$ with $z\in s$
and $i\in\nset d^{\nset k}$ it is the identity, because for $z=z'$ the entry is $\prod_t\ind{i_t=i'_t}$, and for $z\ne z'$ some $t$ has $z_t\ne z'_t$
non-adjacent and the factor of index $t$ vanishes; hence $\alpha(\spow Gk)d^k\le r^k$. For
$d\ge1$ this gives $\alpha(\spow G{(k+1)})^{1/(k+1)}\le r/d$ for all $k$, and the claim follows by
taking the supremum over $k$ and then the infimum over the nonempty family of representations.
For the second inequality let $M$ attain $\minrank_F(G)$; multiplying row $v$ by $M_{vv}^{-1}$ for
every $v$ keeps the rank and the zero entries and gives a $1$-representation, so
$\Hf(G;F)\le\minrank_F(G)$.
\end{proof}

\begin{proposition}\label{prop:duality}
Let $G$ be a graph on a finite set $V$, $F$ a field, $d,e\in\N$, $M$ a $d$-representation of $G$ and
$N$ an $e$-representation of $\compl G$. Then $\card V\,d\,e\le\rank M\cdot\rank N$. Consequently
$\card V\le\Hf(G;F)\cdot\Hf(\compl G;F)$.
\end{proposition}

Bukh and Cox prove that $\Hf$ is multiplicative under the strong product
\cite[Theorem~3, p.~2]{BukhCox2019}.

\begin{proof}
Take rank factorisations $M=WU$ and $N=W'U'$, and put $X_{(u,i,j),(c,c')}=W_{(u,i),c}W'_{(u,j),c'}$
and $Y_{(c,c'),(v,i',j')}=U_{c,(v,i')}U'_{c',(v,j')}$. Then
$(XY)_{(u,i,j),(v,i',j')}=M_{(u,i),(v,i')}N_{(u,j),(v,j')}$, which is $\ind{i=i'}\ind{j=j'}$ for
$u=v$ and $0$ for $u\ne v$, since the factor $N$ vanishes if $u\sim_Gv$ and the factor $M$
otherwise. So $XY$ is the identity and $\card V\,de\le\rank X\le\rank M\rank N$, the number of
columns of $X$. For $d,e\ge1$ this gives $\card V\le fg$ for the nonnegative values
$f=\rank M/d$ and $g=\rank N/e$ of the two nonempty families. If $\card V=0$, the conclusion holds
because both infima are nonnegative. If $\card V>0$, then $g>0$ and $\card V/g\le\inf f$ for every
$g$, so $\inf f>0$ and $\card V/\inf f\le\inf g$.
\end{proof}

%% file: sections/signs.tex

This section proves the lower bound for matrices whose nonzero entries between distinct labels
sit on conflicts of $G_D$. It works over every field, with no condition on the characteristic.

\begin{theorem}\label{thm:sign-matrix}
Let $F$ be a field, $R$ and $S$ finite sets and $D\colon R\times S\to\pmone$ a sign matrix with
conflict graph $G_D$ (\cref{def:conflict}).
\begin{enumerate}[label=(\alph*)]
\item Let $K$ be a finite set, $\lambda\colon K\to V(G_D)$ a map and $M\in F^{K\times K}$ such that
for every vertex $v$ of $G_D$ the principal submatrix of $M$ on the fibre $\lambda^{-1}(v)$ is
invertible (fibres may be empty or of different sizes), and $M_{kk'}=0$ whenever
$\lambda(k)\ne\lambda(k')$ and $\lambda(k),\lambda(k')$ do not conflict. Then
$7\card K\le24\rank M$.
\item $7\card R\card S\le12\minrank_F(G_D)$.
\item $7\card R\card S/12\le\Hf(G_D;F)$ in $\R$.
\end{enumerate}
\end{theorem}

If $R$ or $S$ is empty, then $V(G_D)$ and $K$ are empty and the three parts read $0\le24\rank M$, $0\le12\minrank_F(G_D)$ and $0\le\Hf(G_D;F)$.

The proof of (a) also weights the vertices by the signs of $D$, and the signs can be switched.

\begin{corollary}\label{cor:switched}
In the setting of \cref{thm:sign-matrix} write $(r_k,s_k)$ for the inputs of $\lambda(k)$, and let
$\epsilon$ and $\delta$ range over all maps $R\to\pmone$ and $S\to\pmone$.
\begin{enumerate}[label=(\alph*)]
\item $7\card K+3\sum_{k\in K}D(r_k,s_k)\le24\rank M$.
\item $7\card K+3\sum_{k\in K}\epsilon_{r_k}D(r_k,s_k)\delta_{s_k}\le24\rank M$ for all
$\epsilon,\delta$.
\item $\card R\card S+\sum_{r,s}\epsilon_rD(r,s)\delta_s\le2\alpha(G_D)$ for all $\epsilon,\delta$,
with equality for some $\epsilon,\delta$.
\item $\bigl(7\card R\card S+3\sum_{r,s}\epsilon_rD(r,s)\delta_s\bigr)/12\le\Hf(G_D;F)$ for all
$\epsilon,\delta$; $(2\card R\card S+3\alpha(G_D))/6\le\Hf(G_D;F)$; and
$2\card R\card S+3\alpha(G_D)\le6\minrank_F(G_D)$.
\end{enumerate}
\end{corollary}

The corollary is proved at the end of this section.

Parts (b) and (c) of \cref{thm:sign-matrix} follow from the cases of its part (a) in which
$\lambda$ is the identity of $V(G_D)$ and the projection $V(G_D)\times\nset d\to V(G_D)$; they are
proved in \cref{sec:signs-fitting}. First we prove \cref{thm:sign-matrix}(a).

After the fibre blocks are normalised to identity matrices, each $k\in K$ carries the two answers
$(a,b)$ of $\lambda(k)$. Arrange the four sign classes in the cycle
\[
(1,1)\to(-1,1)\to(-1,-1)\to(1,-1)\to(1,1),
\]
in which consecutive classes differ in one answer, and take three consecutive classes
\[
p_1=(\epsilon,-\delta),\qquad p_2=(\epsilon,\delta),\qquad p_3=(-\epsilon,\delta).
\]
Labels in one class never conflict, so after normalisation the three diagonal blocks are identities; between $p_2$ and $p_1$ only equal inputs $s$, and between $p_3$ and $p_2$ only equal inputs $r$, can carry a nonzero entry.
The middle class $p_2$
is the only one that meets both off-diagonal blocks, and \cref{prop:three-block} counts it five
times: $\card{p_1}+5\card{p_2}+\card{p_3}\le6\rank M$. Moving the middle class once around the cycle
and adding gives every class the weight $7$ and $\rank M$ the weight $24$.

\subsection{Commutators at a generic point}\label{sec:signs-generic}

Let $L$ be a field, $m,n,\mathcal A$ sets, $\xi\colon\mathcal A\to L$, and $\rho_r\colon m\to\mathcal A$,
$\rho_c\colon n\to\mathcal A$ labels of the rows and columns. The \emph{commutator} of
$Y\in L^{m\times n}$ is
\[
\comm\xi{\rho_r}{\rho_c}(Y)_{ij}=\bigl(\xi(\rho_r(i))-\xi(\rho_c(j))\bigr)Y_{ij},
\]
that is $\diag(\xi\circ\rho_r)Y-Y\diag(\xi\circ\rho_c)$ when $m,n$ are finite. It is linear in $Y$
and vanishes on every $Y$ whose nonzero entries all have $\rho_r(i)=\rho_c(j)$.

In the proof of \cref{prop:three-block} the commutator removes the block between $p_3$ and $p_1$
and turns a product of the two off-diagonal blocks into a product of two commutators. The argument
needs the commutators not to decrease the ranks of these blocks. Multiplying the entries of a matrix
by nonzero scalars can lower its rank, and over a finite field the label differences can vanish; so
the labels are taken to be independent indeterminates, and the following lemma shows that the rank
then cannot decrease.

\begin{lemma}\label{lem:generic}
Let $F$ be a field, $m,n,\mathcal B$ finite sets, $\mathcal A,\iota$ sets, $C\in F^{m\times n}$,
$\rho_r\colon m\to\mathcal A$, $\rho_c\colon n\to\mathcal A$, $\sigma_r\colon m\to\mathcal B$,
$\sigma_c\colon n\to\mathcal B$ and $v\colon\mathcal A\to\iota$ injective. Assume that for all $i\in m$, $j\in n$:
\begin{enumerate}[label=(\roman*)]
\item $C_{ij}\ne0$ implies $\sigma_r(i)=\sigma_c(j)$, and
\item $\sigma_r(i)=\sigma_c(j)$ implies $\rho_r(i)\ne\rho_c(j)$.
\end{enumerate}
Let $L$ be the field of fractions of the polynomial ring $F[x_w:w\in\iota]$, $\varphi\colon F\to L$
the inclusion and $\xi(a)=x_{v(a)}\in L$ for $a\in\mathcal A$. Then
$\rank C\le\rank\comm\xi{\rho_r}{\rho_c}(C^\varphi)$.
\end{lemma}

\begin{proof}
Put $A=\comm\xi{\rho_r}{\rho_c}(C^\varphi)$. For $t\in\mathcal B$ let $C_t$ and $A_t$ be $C$ and $A$
with every row $i$ with $\sigma_r(i)\ne t$ replaced by zero.

\emph{Step 1.} $C=\sum_{t\in\mathcal B}C_t$, so $\rank C\le\sum_t\rank C_t$ by subadditivity of rank.

\emph{Step 2: $\rank C_t\le\rank A_t$ for every $t$.} Let $r=\rank C_t$. A matrix of rank $r$ has a
nonzero $r\times r$ minor: there are $e\colon\nset r\to m$ and $f\colon\nset r\to n$ with
$\det C_t[e,f]\ne0$. Let
$P\in F[x]^{\nset r\times\nset r}$ have the entries
\[
P_{ij}=\ind{\sigma_r(e_i)=t}\,\bigl(x_{v(\rho_r(e_i))}-x_{v(\rho_c(f_j))}\bigr)\,C_{e_if_j}.
\]
The inclusion $\Psi\colon F[x]\to L$ is an injective ring homomorphism with $\Psi(P)=A_t[e,f]$, so
$\det A_t[e,f]=\Psi(\det P)$. Evaluate $P$ at the point $x^0\in F^\iota$ with $x^0_w=1$ if
$w=v(\rho_r(i'))$ for some row $i'$ with $\sigma_r(i')=t$, and $x^0_w=0$ otherwise. We claim
$P(x^0)=C_t[e,f]$. Both entries vanish if $\sigma_r(e_i)\ne t$ or $C_{e_if_j}=0$. Otherwise
$\sigma_c(f_j)=t$ by (i); $x^0_{v(\rho_r(e_i))}=1$ with the witness $i'=e_i$; and
$x^0_{v(\rho_c(f_j))}=0$, since a row $i'$ with $\sigma_r(i')=t$ and $v(\rho_r(i'))=v(\rho_c(f_j))$
would have $\rho_r(i')=\rho_c(f_j)$ by injectivity of $v$ and $\sigma_r(i')=\sigma_c(f_j)$,
against (ii). So $P(x^0)_{ij}=(1-0)C_{e_if_j}$. Evaluation is a ring homomorphism, hence
$(\det P)(x^0)=\det C_t[e,f]\ne0$, so $\det P\ne0$ and $\det A_t[e,f]\ne0$; an invertible minor
of size $r$ bounds the rank from below, so $r\le\rank A_t$. The point $x^0$ depends on $t$: each
minor is certified by its own evaluation, which is legitimate because the conclusion $\det P\ne0$ is
a statement about a polynomial, and only this polynomial is then mapped into the common field $L$.

\emph{Step 3: $\sum_t\rank A_t\le\rank A$.} By (i), $A_{ij}=0$ whenever $\sigma_r(i)\ne\sigma_c(j)$. For $s\subseteq\mathcal B$ let $A_{(s)}$ be $A$ with the rows $\sigma_r(i)\notin s$ replaced by zero; induction on $s$ gives $\sum_{t\in s}\rank A_t\le\rank A_{(s)}$, and $s=\mathcal B$ is the claim. For $t\notin s$ put $B=A_{(s\cup\{t\})}$; its entries with exactly one of $\sigma_r(i)=t$, $\sigma_c(j)=t$ vanish, so $A_tw=Bw'$ and $A_{(s)}w=Bw''$, where $w'$ and $w''$ keep the entries $w_j$ with $\sigma_c(j)=t$, respectively $\sigma_c(j)\ne t$, and replace the others by zero. Both column spaces thus lie in that of $B$, and they meet in $0$, since vectors of the first vanish on the rows $\sigma_r(i)\ne t$ and those of the second on the rows $\sigma_r(i)=t$. Hence $\rank A_t+\rank A_{(s)}\le\rank B$.

Steps 1 to 3 give $\rank C\le\sum_t\rank C_t\le\sum_t\rank A_t\le\rank A$.
\end{proof}

\subsection{Three sign classes}\label{sec:signs-three}

\begin{proposition}\label{prop:three-block}
Let $F$ be a field, $K,\mathcal A,\mathcal B$ finite sets, $M\in F^{K\times K}$, $p_1,p_2,p_3$ predicates on
$K$, $\rho\colon K\to\mathcal A$ and $\sigma\colon K\to\mathcal B$. Assume that $M_{kk'}=\ind{k=k'}$ for
$i\in\{1,2,3\}$ and all $k,k'$ with $p_i(k)$ and $p_i(k')$, and that for all $k,k'\in K$:
\begin{enumerate}[label=(R\arabic*)]
\item if $p_2(k)$, $p_1(k')$ and $M_{kk'}\ne0$, then $\rho(k)=\rho(k')$;
\item if $p_3(k)$, $p_2(k')$ and $M_{kk'}\ne0$, then $\sigma(k)=\sigma(k')$;
\item if $p_3(k)$, $p_1(k')$ and $M_{kk'}\ne0$, then $\rho(k)=\rho(k')$ or $\sigma(k)=\sigma(k')$;
\item if $p_3(k)$, $p_2(k')$ and $\sigma(k)=\sigma(k')$, then $\rho(k)\ne\rho(k')$;
\item if $p_2(k)$, $p_1(k')$ and $\rho(k)=\rho(k')$, then $\sigma(k)\ne\sigma(k')$.
\end{enumerate}
Then $\card{\{k:p_1(k)\}}+5\card{\{k:p_2(k)\}}+\card{\{k:p_3(k)\}}\le6\rank M$.
\end{proposition}

The predicates need not be disjoint. The proof uses three standard facts: a rank factorisation
$M=WU$ through $F^{\rank M}$, Sylvester's inequality $\rank P+\rank Q\le\rank PQ+N$ for
$P\in F^{a\times N}$, $Q\in F^{N\times b}$, and $\rank P+\rank Q\le N$ when moreover $PQ=0$.

\begin{proof}
Let $N=\rank M$ and $M=WU$ with $W\in F^{K\times\nset N}$, $U\in F^{\nset N\times K}$ (a rank
factorisation). Let $K_i=\{k:p_i(k)\}$, $g_i=\card{K_i}$, $W_i$ the rows of $W$ in $K_i$ and $U_i$
the columns of $U$ in $K_i$, and let $\rho_i,\sigma_i$ be the restrictions of $\rho,\sigma$ to
$K_i$. Then $W_iU_j=M[K_i,K_j]$, so $W_iU_i=I$. Put
\[
A=W_3U_2,\qquad B=W_2U_1,\qquad C=W_3U_1,\qquad T=AB-C=W_3(U_2W_2-I)U_1 .
\]
The hypotheses (R2), (R4) concern $A$, (R1), (R5) concern $B$, and (R3) concerns $C$. Let $L$ be
the field of fractions of $F[x_a,y_b:a\in\mathcal A,\ b\in\mathcal B]$ (variables indexed by the disjoint
union $\mathcal A\sqcup\mathcal B$), $\varphi\colon F\to L$ the inclusion, $\xi(a)=x_a$, $\eta(b)=y_b$, and
\[
X=\comm\xi{\rho_3}{\rho_2}(A^\varphi)\in L^{K_3\times K_2},\qquad
Y=\comm\eta{\sigma_2}{\sigma_1}(B^\varphi)\in L^{K_2\times K_1}.
\]
The proof rests on the identity
\[
\comm\xi{\rho_3}{\rho_1}\bigl(\comm\eta{\sigma_3}{\sigma_1}(T^\varphi)\bigr)=XY,
\qquad T^\varphi=A^\varphi B^\varphi-C^\varphi:
\]
a double commutator annihilates the outer block $C$ and turns the product $AB$ into the product
of the commutators of the two intervening blocks.

\emph{Ranks of the factors.} From $W_iU_i=I$ we get $g_i\le\rank U_i$ and $g_i\le\rank W_i$; we
use $g_1\le\rank U_1$, $g_2\le\rank U_2$, $g_2\le\rank W_2$, $g_3\le\rank W_3$. Sylvester's
inequality gives
\[
\rank W_2+\rank U_1\le\rank B+N,\qquad\rank W_3+\rank U_2\le\rank A+N.
\]

\emph{The defect.} Since $(U_2W_2-I)U_2=U_2-U_2=0$, we have $\rank(U_2W_2-I)+\rank U_2\le N$.
As $\rank T\le\rank(U_2W_2-I)$ and $g_2\le\rank U_2$, this gives $\rank T+g_2\le N$.

\emph{Two generic commutators.} \Cref{lem:generic} for $C=A$ with commutator labels
$\rho_3,\rho_2$, block labels $\sigma_3,\sigma_2$, hypotheses (R2), (R4) and $v$ the inclusion of
$\mathcal A$, and for $C=B$ with commutator labels $\sigma_2,\sigma_1$, block labels $\rho_2,\rho_1$,
hypotheses (R1), (R5) and $v$ the inclusion of $\mathcal B$, gives $\rank A\le\rank X$ and
$\rank B\le\rank Y$.

\emph{Proof of the identity.} Entrywise, from $\xi_1-\xi_3=(\xi_1-\xi_2)+(\xi_2-\xi_3)$, the
commutator obeys the product rule
\[
\comm\xi{\rho}{\rho''}(PQ)=\comm\xi{\rho}{\rho'}(P)\,Q+P\,\comm\xi{\rho'}{\rho''}(Q)
\]
for any label $\rho'$ of the inner index. A nonzero entry of $A^\varphi$, $B^\varphi$ or
$C^\varphi$ is the image of a nonzero entry of $A$, $B$ or $C$. By the product rule with inner
label $\sigma_2$, and since $\comm\eta{\sigma_3}{\sigma_2}(A^\varphi)=0$ by (R2),
$\comm\eta{\sigma_3}{\sigma_1}(A^\varphi B^\varphi)=A^\varphi Y$. By the product rule with inner
label $\rho_2$, $\comm\xi{\rho_3}{\rho_1}(A^\varphi Y)=XY+A^\varphi\comm\xi{\rho_2}{\rho_1}(Y)$,
and the last commutator is zero: its entry $(i,j)$ is
$(\xi(\rho_2(i))-\xi(\rho_1(j)))(\eta(\sigma_2(i))-\eta(\sigma_1(j)))B^\varphi_{ij}$, and (R1) makes
the first factor vanish wherever the last is nonzero. In the same way each nonzero entry of $C$ has
$\rho_3(i)=\rho_1(j)$ or $\sigma_3(i)=\sigma_1(j)$ by (R3), so the double commutator of $C^\varphi$
is zero. Linearity gives the identity.

\emph{Rank bounds.} A commutator $\diag(\xi\circ\rho_r)Z-Z\diag(\xi\circ\rho_c)$ is a sum of two
matrices of rank at most $\rank Z$, so by subadditivity of rank it has at most twice the rank of
its argument $Z$. Applied twice to the identity, and since rank does not increase under the ring
homomorphism $\varphi$,
\[
\rank XY\le4\rank T^\varphi\le4\rank T.
\]
Sylvester's inequality with inner dimension $g_2$ gives $\rank X+\rank Y\le\rank XY+g_2$.

\emph{Conclusion.} Adding the bounds,
\begin{align*}
g_1+2g_2+g_3&\le\rank U_1+\rank W_2+\rank U_2+\rank W_3\le\rank A+\rank B+2N\\
&\le\rank X+\rank Y+2N\le\rank XY+g_2+2N\le4\rank T+g_2+2N,
\end{align*}
and $4\rank T\le4N-4g_2$. Hence $g_1+5g_2+g_3\le6N$.
\end{proof}

\subsection{Rotating the middle class}\label{sec:signs-proof}

\begin{proof}[Proof of \cref{thm:sign-matrix}(a)]
\emph{Normalisation.} For $k\in K$ let $B_k$ be the principal submatrix of $M$ on the fibre of
$\lambda(k)$, and let $\Delta\in F^{K\times K}$ have $\Delta_{kk''}=(B_k^{-1})_{kk''}$ if
$\lambda(k'')=\lambda(k)$ and $\Delta_{kk''}=0$ otherwise. Put $M'=\Delta M$, so
$\rank M'\le\rank M$. If $\lambda(k)=\lambda(k')$, the sum $M'_{kk'}=\sum_{k''}\Delta_{kk''}M_{k''k'}$
runs over the fibre and equals $(B_k^{-1}B_k)_{kk'}=\ind{k=k'}$. If $\lambda(k)\ne\lambda(k')$ do
not conflict, every term with $\lambda(k'')=\lambda(k)$ has $M_{k''k'}=0$ by hypothesis, so
$M'_{kk'}=0$. Thus
\begin{enumerate}[label=(N\arabic*)]
\item $M'_{kk'}=\ind{k=k'}$ whenever $\lambda(k)=\lambda(k')$, and
\item $M'_{kk'}=0$ whenever $\lambda(k)\ne\lambda(k')$ do not conflict.
\end{enumerate}
Write $(a_k,b_k,r_k,s_k)$ for the answers and inputs of $\lambda(k)$ and
$n(a,b)=\card{\{k:a_k=a,\ b_k=b\}}$.

\emph{One middle class.} Two facts are used. If $a_k=a_{k'}$ and $b_k=b_{k'}$, then
$M'_{kk'}=\ind{k=k'}$: either $\lambda(k)=\lambda(k')$ and (N1) applies, or $k\ne k'$ and the
labels do not conflict, since a conflict needs different answers, and (N2) applies. By (N2),
$M'_{kk'}\ne0$ implies $\lambda(k)=\lambda(k')$ or a conflict. Let $\epsilon,\delta\in\pmone$ and
apply \cref{prop:three-block} to $M'$ with $p_1,p_2,p_3$ the classes $(\epsilon,-\delta)$,
$(\epsilon,\delta)$, $(-\epsilon,\delta)$, $\rho(k)=s_k$ and $\sigma(k)=r_k$. The diagonal blocks are
identities by the first fact. (R1): for $k\in p_2$, $k'\in p_1$ the answers $b$ differ, so
$\lambda(k)\ne\lambda(k')$ ($u\ne-u$ in $\pmone$); the answers $a$ agree, so a conflict has
$s_k=s_{k'}$. (R2): for $k\in p_3$, $k'\in p_2$ the answers $a$ differ and $b$ agree, so a conflict
has $r_k=r_{k'}$. (R3): for $k\in p_3$, $k'\in p_1$ the labels differ, and a conflict has
$r_k=r_{k'}$ or $s_k=s_{k'}$. (R4): if $k\in p_3$, $k'\in p_2$ had $r_k=r_{k'}$ and $s_k=s_{k'}$,
then $-\epsilon\delta=a_kb_k=D(r_k,s_k)=a_{k'}b_{k'}=\epsilon\delta$, impossible. (R5): likewise
$k\in p_2$, $k'\in p_1$ with equal inputs would give $\epsilon\delta=-\epsilon\delta$. Hence
\[
n(\epsilon,-\delta)+5n(\epsilon,\delta)+n(-\epsilon,\delta)\le6\rank M'.\tag{$\ast$}
\]

\emph{Summing.} Adding this inequality over the four pairs $(\epsilon,\delta)\in\pmone^2$, every
class receives the weight $5$ once as the middle class and the weight $1$ twice, as a class
adjacent to the middle one. Since $\card K=n(1,1)+n(-1,1)+n(-1,-1)+n(1,-1)$, this gives
$7\card K\le24\rank M'\le24\rank M$.
\end{proof}

\subsection{Scalar and block fitting}\label{sec:signs-fitting}

\begin{proof}[Proof of \cref{thm:sign-matrix}(b), (c)]
Write $V=V(G_D)$; recall $\card V=2\card R\card S$ (\cref{sec:conflict}). (b) The set of ranks in
\cref{def:minrank} contains $\rank I$, so it is a nonempty set of natural numbers and its least
element is attained: some $M\in F^{V\times V}$ has $M_{vv}\ne0$ for all $v$, $M_{uv}=0$ for all
distinct non-adjacent $u,v$, and $\rank M=\minrank_F(G_D)$. Apply (a) with $K=V$ and $\lambda$ the
identity. The fibre of $v$ is $\{v\}$, where the principal submatrix is the invertible $1\times1$
matrix $(M_{vv})$; if $\lambda(k)\ne\lambda(k')$ and these do not conflict, then $k,k'$ are distinct
and non-adjacent, so $M_{kk'}=0$. Hence $7\card V\le24\minrank_F(G_D)$, and dividing
$14\card R\card S\le24\minrank_F(G_D)$ by two gives (b).

(c) Let $d\ge1$ and let $M$ be a $d$-representation of $G_D$ over $F$. Apply (a) with
$K=V\times\nset d$ and $\lambda(v,i)=v$. The principal submatrix of $M$ on the fibre
$\{v\}\times\nset d$ is $(\ind{i=j})_{i,j}$, the identity; if $\lambda(k)=u$ and $\lambda(k')=v$ are
distinct and do not conflict, then $M_{kk'}=0$ by \cref{def:representation}. So
$7\card V\,d\le24\rank M$, that is, $7\card R\card S/12=7\card V/24\le\rank M/d$. This holds for
every member of the family defining $\Hf(G_D;F)$, which is nonempty since it contains the identity
$1$-representation; so the infimum is at least $7\card R\card S/12$.
\end{proof}

\subsection{Switching signs}\label{sec:signs-switch}

\begin{proof}[Proof of \cref{cor:switched}]
(a) Let $M'$ and $n(a,b)$ be as in the proof of \cref{thm:sign-matrix}(a). Adding $(\ast)$ at
$(\epsilon,\delta)=(1,1)$ and at $(-1,-1)$ and doubling gives
$10(n(1,1)+n(-1,-1))+4(n(1,-1)+n(-1,1))\le24\rank M'\le24\rank M$. Since $D(r_k,s_k)=a_kb_k$, the
left side is $7\card K+3\sum_kD(r_k,s_k)$.

(b) Let $D'(r,s)=\epsilon_rD(r,s)\delta_s$. The map $(r,s,a,b)\mapsto(r,s,\epsilon_ra,b\delta_s)$
takes vertices of $D$ to vertices of $D'$, and two vertices are equal, or conflict, if and only if
their images are, since it keeps the inputs and changes the answers at a given input in the same
way. So $M$ with $\lambda$ followed by this map satisfies the hypotheses of \cref{thm:sign-matrix}(a)
for $D'$, and (a) for $D'$ is (b).

(c) The vertices $v$ with $a_v=\epsilon_{r_v}$ and $b_v=\delta_{s_v}$ form an independent set of
$G_D$, since two of them with the same $r$ have the same $a$ and two with the same $s$ the same
$b$. The cell $(r,s)$ contains one of them if $\epsilon_r\delta_s=D(r,s)$ and none otherwise, so
there are $\sum_{r,s}(1+\epsilon_rD(r,s)\delta_s)/2$ of them; this gives the inequality. Let $I$ be
an independent set with $\alpha(G_D)$ elements. Its vertices with a common input $r$ have a common
answer $a$, and those with a common $s$ a common $b$; let $\epsilon_r$ and $\delta_s$ be these
answers, and $1$ where no vertex of $I$ has the input. Then $I$ lies in the set above, which gives
equality.

(d) Let $d\ge1$ and let $M$ be a $d$-representation of $G_D$. Part (b) with $K=V(G_D)\times\nset d$
and $\lambda(v,i)=v$, as in the proof of \cref{thm:sign-matrix}(c), gives
$7\cdot2\card R\card S\,d+3d\sum_v\epsilon_{r_v}D(r_v,s_v)\delta_{s_v}\le24\rank M$, and the sum over
the vertices is twice the sum over the cells. Dividing by $24d$ and taking the infimum gives the
first bound. With $\epsilon,\delta$ as in the equality case of (c),
$\sum_{r,s}\epsilon_rD(r,s)\delta_s=2\alpha(G_D)-\card R\card S$, and the first bound becomes the
second. For the third, (b) with $K=V(G_D)$, $\lambda$ the identity and $M$ attaining
$\minrank_F(G_D)$, as in the proof of \cref{thm:sign-matrix}(b), gives
$14\card R\card S+6\sum_{r,s}\epsilon_rD(r,s)\delta_s\le24\minrank_F(G_D)$, and the same choice of
$\epsilon,\delta$ gives $8\card R\card S+12\alpha(G_D)\le24\minrank_F(G_D)$.
\end{proof}

%% file: sections/flags.tex

This section proves a lower bound for the rank of a block matrix whose blocks above the diagonal
may be nonzero only where two indices share a subspace, and, from the same construction, an upper
bound for the fractional Haemers number.

Consider first one level $a=n/2$, with $n\ge2$ even. Attach to every index $i$ of a block matrix
$M$ over a field $K$ a flag pair $(P_i,Q_i)$ on $\{a\}$ in $K^n$ (\cref{def:flag-pair}), allow
$M_{ij}\ne0$ for $i<j$ only if $P_j(a)=Q_i(a)$, and let $G_i$ be the adapted matrix of
$(P_i,Q_i)$ (\cref{sec:flags-bases}). If $P_j(a)=Q_i(a)$, the matrix $G_i^{-1}G_j$, which
expresses the basis at $j$ in the basis at $i$, has a zero upper-left $a\times a$ corner (the second
step of the proof of \cref{lem:tensor-zero}). The rank bound comes from enlarging the corner: we
pass to tensor powers of $K^n$, keep only the coordinates indexed by words with many small
letters, and on these coordinates all blocks above the diagonal vanish. Several levels and several
colours are handled at once.

\begin{definition}\label{def:flag-pair}
Let $K$ be a field, $n\in\N$ and $J\subseteq\N$ finite. A \emph{flag pair on $J$ in $K^n$} is a pair
of maps $P,Q$ from $\N$ to the subspaces of $K^n$ such that for all $a\in J$: $\dim P(a)=a$,
$\dim Q(a)=n\tm a$, $P(a)\cap Q(a)=0$ and $P(a)+Q(a)=K^n$; and for all $a,a'\in J$ with $a\le a'$:
$P(a)\subseteq P(a')$ and $Q(a')\subseteq Q(a)$.
\end{definition}

\begin{definition}\label{def:centred-sum}
For $n\in\N$ and a finite $J\subseteq\N$ let
\[
\cbeta nJ=\gam n\Bigl(\Bigl\{x\in\R^n:\ \sum_{l\in\nset n,\ l<a}(x_l-\mean x)>0\ \text{for all }a\in J\Bigr\}\Bigr),
\qquad \mean x=\frac1n\sum_{i\in\nset n}x_i,
\]
the probability that all partial sums at the levels $a\in J$ of the centred coordinates of a
standard Gaussian vector are positive.
\end{definition}

\begin{theorem}\label{thm:flag-chain}
\begin{enumerate}[label=(\arabic*)]
\item Let $K$ be a field and $m,p\in\N$. For $c\in\nset p$ let $n_c\in\N$ and let $J_c\subseteq\N$ be
finite, with $n_c\ge2$ and $1\le a<n_c$ for all $a\in J_c$. For $i\in\nset m$ and $c\in\nset p$ let
$(P^c_i,Q^c_i)$ be a flag pair on $J_c$ in $K^{n_c}$. Let $b\colon\nset m\to\N$ and let $M$ be a
block matrix over $K$ with block sizes $b$ such that
(i) $M_{ii}$ is invertible for every $i\in\nset m$, and
(ii) for all $i<j$ in $\nset m$ with $M_{ij}\ne0$ there are $c\in\nset p$ and $a,a'\in J_c$ with
$P^c_j(a)=Q^c_i(a')$. Then
\[
\Bigl(\prod_{c\in\nset p}\cbeta{n_c}{J_c}\Bigr)\sum_{i\in\nset m}b_i\le\rank M .
\]
\item For every $n\ge2$, $\cbeta n{\{1,\dots,n-1\}}=1/n$.
\item For every real $\delta$ with $0<\delta<1/2$ and every $n\ge2$,
\[
\tfrac34\,\Phibar\bigl(4\delta^{-3/2}\bigr)\le\cbeta n{J_\delta},\qquad
J_\delta=\{a\in\{1,\dots,n-1\}:\ \delta n\le a\le(1-\delta)n\}.
\]
\end{enumerate}
\end{theorem}

Only the blocks above the diagonal are constrained, $M$ need not be symmetric, and the blocks may
have different sizes. Petalas \cite{Petalas2026} states that over every field the least rank of
block fitting matrices with $d\times d$ identity diagonal blocks, a prescribed directed pattern $Z$
of zero blocks and, at each index, a complete flag in $K^d$ that every block incident to it maps
compatibly (the flag of the column index into the flag of the row index, level by level), equals
$d\mu_K(Z)$, where $\mu_K(Z)$ is the least rank of a scalar fitting matrix with the pattern $Z$. In
\cref{thm:flag-chain} the flags only decide which blocks above the diagonal may be nonzero, and
those blocks are otherwise arbitrary. The three parts are proved in \cref{sec:bridge}; part (1)
rests on the inequality at a finite length proved in \cref{sec:flags-finite}.

\subsection{Adapted bases}\label{sec:flags-bases}

Let $K$ be a field and $n\in\N$, and fix once and for all an ordered basis of every subspace of
$K^n$; the adapted matrices below are formed from these bases. Let $J\subseteq\N$ be finite and
$(P,Q)$ a flag pair on $J$ in $K^n$. Put $\tilde P(a)=P(a)$ and $\tilde Q(a)=Q(a)$ for $a\in J$,
and $\tilde P(a)=\tilde Q(a)=K^n$ otherwise. For $k\in\N$ let $s(k)$ be the largest $a\in J$ with
$a\le k$, or $0$ if there is none, let $e(k)$ be the least element of $\{n\}\cup\{a\in J:a>k\}$,
and let $V(k)=\tilde P(e(k))\cap\tilde Q(s(k))$. For $k<n$ we have $s(k)\le k<e(k)$, and $s$ and
$e$ take the values $s(k)$ and $e(k)$ at every $k'$ with $s(k)\le k'<e(k)$, so $V(s(k))=V(k)$. Let
$v_k$ be the vector of index $k-s(k)$ of the fixed basis of $V(s(k))$, or $0$ if that basis has at
most $k-s(k)$ vectors. The \emph{adapted matrix} of $(P,Q)$ is $G\in K^{\nset n\times\nset n}$ with
columns $v_0,\dots,v_{n-1}$, so that $Gx=\sum_kx_kv_k$.

\begin{lemma}\label{lem:adapted}
Let $(P,Q)$ be a flag pair on $J$ in $K^n$ with $1\le a<n$ for all $a\in J$, and let $v_k$ and $G$
be as above. For $a\in J$ and $k\in\N$: if $k<a$ then $v_k\in P(a)$, and if $a\le k<n$ then
$v_k\in Q(a)$. The vectors $v_0,\dots,v_{n-1}$ are linearly independent, and $G$ is invertible.
\end{lemma}

\begin{proof}
Let $k<n$. As $0,n\notin J$, the levels $e(k)\in J\cup\{n\}$ and $s(k)\in J\cup\{0\}$ give
$\dim\tilde P(e(k))=e(k)$ and $\dim\tilde Q(s(k))=n-s(k)$, so $\dim V(k)\ge e(k)-s(k)>k-s(k)$ by
the dimension formula for the sum and the intersection of two subspaces; hence $v_k$ is a vector of
the basis of $V(s(k))=V(k)$.

Let $a\in J$ and $k<a$. Then $e(k)\le a<n$, so $e(k)\in J$ and $v_k\in P(e(k))\subseteq P(a)$. Let
$a\in J$ and $a\le k<n$. Then $1\le a\le s(k)$, so $s(k)\in J$ and $v_k\in Q(s(k))\subseteq Q(a)$.

Let $\sum_{k\in\nset n}g_kv_k=0$. For $a\in\{0,n\}\cup J$ we have $\sum_{k<a}g_kv_k=0$: for $a=0$
and $a=n$ this is clear, and for $a\in J$ the vector $x=\sum_{k<a}g_kv_k$ lies in $P(a)$ and
$-x=\sum_{a\le k<n}g_kv_k$ lies in $Q(a)$, so $x\in P(a)\cap Q(a)=0$. Fix $k\in\nset n$ and write
$s=s(k)$, $e=e(k)$. Subtracting the relations at $s$ and at $e$ gives $\sum_{s\le k'<e}g_{k'}v_{k'}=0$,
and for these $k'$ the vector $v_{k'}$ is the basis vector of index $k'-s$ of $V(s)$. The coordinate
of index $k-s$ gives $g_k=0$. So the $n$ columns of $G$ are linearly independent, and $G$ is
invertible.
\end{proof}

For a finite set $X$, finite sets $\kappa_x$ and square matrices $A_x\in K^{\kappa_x\times\kappa_x}$,
$x\in X$, the Kronecker product $\bigotimes_xA_x$ is the matrix on $\prod_x\kappa_x$ with entries
$(\bigotimes_xA_x)_{\omega',\omega}=\prod_x(A_x)_{\omega'_x,\omega_x}$. Expanding the product of
sums, $(\bigotimes_xA_x)(\bigotimes_xB_x)=\bigotimes_x(A_xB_x)$, and $\bigotimes_xI=I$; hence if
every $A_x$ is invertible, so is $\bigotimes_xA_x$, with inverse $\bigotimes_xA_x^{-1}$. We write
$A^{\otimes\ell}=\bigotimes_{t\in\nset\ell}A$; for $A\in K^{\nset n\times\nset n}$ it is indexed by
the maps $\nset\ell\to\nset n$.

\subsection{Threshold words}\label{sec:flags-words}

\begin{definition}\label{def:threshold-words}
Let $n,\ell\in\N$. A \emph{word} of length $\ell$ over $\nset n$ is a map $w\colon\nset\ell\to\nset
n$. For $a\in\N$, $\lc(w,a)$ is the number of $t\in\nset\ell$ with $w_t<a$. For a finite
$J\subseteq\N$, $\TW(n,\ell,J)$ is the set of words $w$ of length $\ell$ over $\nset n$ with
$\ell a<n\lc(w,a)$ for all $a\in J$.
\end{definition}

If $w,w'\in\TW(n,\ell,J)$ and $a,a'\in J$ satisfy $a+a'=n$, then some $t\in\nset\ell$ has
$w_t<a'$ and $w'_t<a$: indeed $n\ell=\ell a'+\ell a<n(\lc(w,a')+\lc(w',a))$, so the two sets
$\{t:w_t<a'\}$ and $\{t:w'_t<a\}$ of positions have more than $\ell$ elements together and meet.

For example, let $n=3$, $J=\{1,2\}$ and $\ell=4$; the words $w=0012$ and $w'=1200$, written as
$w_0w_1w_2w_3$, lie in $\TW(3,4,\{1,2\})$, since each has two letters below $1$ and three below
$2$. With $a=1$, $a'=2$ the positions with $w_t<2$ are $0,1,2$, those with $w'_t<1$ are $2,3$, and
they meet exactly at $t=2$, where $w_2=1$ and $w'_2=0$.

\begin{lemma}\label{lem:tensor-zero}
Let $K$ be a field, $n,\ell\in\N$, $J\subseteq\N$ finite with $1\le a<n$ for all $a\in J$, and let
$(P,Q)$ and $(P',Q')$ be flag pairs on $J$ in $K^n$ with adapted matrices $G$ and $G'$. If $a,a'\in
J$ and $P'(a)=Q(a')$, then for all $w,w'\in\TW(n,\ell,J)$
\[
\bigl((G^{\otimes\ell})^{-1}G'^{\otimes\ell}\bigr)_{w,w'}=0 .
\]
\end{lemma}

\begin{proof}
First, $a=\dim P'(a)=\dim Q(a')=n-a'$ because $a'<n$, so $a+a'=n$. Next, $(G^{-1}G')_{k',k}=0$ for
all $k<a$ and $k'<a'$. Indeed, column $k$ of $G^{-1}G'$ is $x=G^{-1}v'_k$, where $v'_k$ is column
$k$ of $G'$, and $Gx=v'_k\in P'(a)=Q(a')$ by \cref{lem:adapted}. Write $x=x_<+x_\ge$, where $x_<$
keeps the coordinates of index less than $a'$ and $x_\ge$ the others. By \cref{lem:adapted},
$Gx_<=\sum_{j<a'}x_jv_j\in P(a')$ and $Gx_\ge\in Q(a')$, so $Gx_<=v'_k-Gx_\ge\in P(a')\cap
Q(a')=0$; as $G$ is invertible, $x_<=0$, and in particular $x_{k'}=0$.
Since $G$ is invertible, $(G^{\otimes\ell})^{-1}G'^{\otimes\ell}=(G^{-1}G')^{\otimes\ell}$, whose
$(w,w')$ entry is $\prod_{t\in\nset\ell}(G^{-1}G')_{w_t,w'_t}$. By the observation after
\cref{def:threshold-words} some $t$ has $w_t<a'$ and $w'_t<a$, and the factor of index $t$
vanishes.
\end{proof}

In the example above, for flag pairs $(P,Q)$ and $(P',Q')$ on $\{1,2\}$ in $K^3$ with
$P'(1)=Q(2)$, the vanishing factor is the entry $(G^{-1}G')_{1,0}$ in row $1$ and column $0$ of the
change of basis, and it is $0$.

\subsection{Bounds at a finite length}\label{sec:flags-finite}

\begin{proposition}\label{prop:shared-flags}
Let $K$ be a field.
\begin{enumerate}[label=(\alph*)]
\item Let $m$, $p$, $n_c$, $J_c$, $(P^c_i,Q^c_i)$, $b$ and $M$ be as in \cref{thm:flag-chain}(1),
except that $n_c\ge2$ is not assumed: only $1\le a<n_c$ for all $c\in\nset p$ and $a\in J_c$. Then
for every $\ell\in\N$
\[
\Bigl(\sum_{i\in\nset m}b_i\Bigr)\prod_{c\in\nset p}\card{\TW(n_c,\ell,J_c)}
\le\rank M\cdot\prod_{c\in\nset p}n_c^{\ell} .
\]
\item Let $G$ be a graph on a finite set $V$, $n\in\N$ and $J\subseteq\N$ finite with $1\le a<n$
for all $a\in J$. For every $v\in V$ let $(P_v,Q_v)$ be a flag pair on $J$ in $K^n$, and assume that
for all distinct non-adjacent $u,v\in V$ there are $a,a'\in J$ with $P_v(a)=Q_u(a')$. Then
$\Hf(G;K)\le n^\ell/\card{\TW(n,\ell,J)}$ for every $\ell\in\N$ with $\TW(n,\ell,J)\ne\emptyset$.
\item In the setting of (b), if $\cbeta nJ>0$, then $\Hf(G;K)\le\cbeta nJ^{-1}$.
\item In the setting of (b), if $n\ge2$ and $J=\{1,\dots,n-1\}$, then $\Hf(G;K)\le n$.
\end{enumerate}
\end{proposition}

The same restricted tensor matrices give the lower bound (a) for the rank of a prescribed block
matrix and the upper bound (b) for the fractional Haemers number, where the representation is built
from them. Parts (c) and (d) are proved in \cref{sec:bridge}.

\begin{proof}[Proof of (a)]
Let $G_{i,c}$ be the adapted matrix of $(P^c_i,Q^c_i)$, let $\Omega=\prod_{c}\nset{n_c}^{\nset\ell}$,
$W=\prod_c\TW(n_c,\ell,J_c)\subseteq\Omega$ and $T_i=\bigotimes_{c}G_{i,c}^{\otimes\ell}$ on
$\Omega$. By \cref{lem:adapted} and the rules for Kronecker products, every $T_i$ is invertible and
$T_i^{-1}T_j=\bigotimes_c(G_{i,c}^{\otimes\ell})^{-1}G_{j,c}^{\otimes\ell}$. If $i<j$, $M_{ij}\ne0$
and $w,w'\in W$, the factor of $(T_i^{-1}T_j)_{w,w'}$ of the colour $c$ given by (ii) of
\cref{thm:flag-chain}(1) vanishes by \cref{lem:tensor-zero}, so $(T_i^{-1}T_j)_{w,w'}=0$.

Let $I=\bigsqcup_i\nset{b_i}$, write $i(q)=i$ for $q=\langle i,x\rangle\in I$, and define $N$ on
$I\times W$ by $N_{(q,w),(q',w')}=M_{qq'}(T_{i(q)}^{-1}T_{i(q')})_{w,w'}$. With a rank
factorisation $M=XY$, where $X\in K^{I\times\nset r}$, $Y\in K^{\nset r\times I}$ and $r=\rank M$,
we have $N=AB$ for
\[
A_{(q,w),(d,\omega)}=X_{qd}\,(T_{i(q)}^{-1})_{w,\omega},\qquad
B_{(d,\omega),(q',w')}=Y_{dq'}\,(T_{i(q')})_{\omega,w'}\qquad((d,\omega)\in\nset r\times\Omega),
\]
so $\rank N\le r\card\Omega$. On the other hand $N_{(q,w),(q',w')}=0$ whenever $i(q)<i(q')$, since then
$M_{i(q)i(q')}=0$ or the second factor vanishes, so $N$
is block triangular for the partition of $I\times W$ by $i(q)$, taken in decreasing order of $i$,
and its diagonal block of index $i$ is $M_{ii}\otimes I_W$, with determinant
$\det(M_{ii})^{\card W}\ne0$. As the determinant of a block triangular matrix is the product of the
determinants of its diagonal blocks, $N$ is invertible and $(\sum_ib_i)\card W=\rank N\le\rank
M\cdot\card\Omega$, where $\card W=\prod_c\card{\TW(n_c,\ell,J_c)}$ and $\card\Omega=\prod_cn_c^\ell$.
\end{proof}

\begin{proof}[Proof of (b)]
Put $W=\TW(n,\ell,J)$ and $d=\card W\ge1$, and fix a bijection $e\colon\nset d\to W$. For $v\in V$
let $E_v$ be the adapted matrix of $(P_v,Q_v)$, invertible by \cref{lem:adapted}, and
$T_v=E_v^{\otimes\ell}$, indexed by the words $\nset n^{\nset\ell}$ and invertible. Define
\[
M_{(u,i),(v,j)}=(T_u^{-1}T_v)_{e(i),e(j)}\qquad(u,v\in V,\ i,j\in\nset d).
\]
For $u=v$ the entry is $\ind{e(i)=e(j)}=\ind{i=j}$. If $u\ne v$ are non-adjacent, take $a,a'\in J$
with $P_v(a)=Q_u(a')$; since $e(i),e(j)\in W$, \cref{lem:tensor-zero} for the flag pairs of $u$
and $v$ gives $M_{(u,i),(v,j)}=0$. So $M$ is a $d$-representation of $G$. Moreover $M=XY$ with
$X_{(u,i),\omega}=(T_u^{-1})_{e(i),\omega}$ and $Y_{\omega,(v,j)}=(T_v)_{\omega,e(j)}$ for
$\omega\in\nset n^{\nset\ell}$, so $\rank M\le n^\ell$, the number of columns of $X$. By the
remark after \cref{def:representation}, $\Hf(G;K)\le\rank M/d\le n^\ell/\card W$.
\end{proof}

At length one the threshold words are counted directly, and the bound of \cref{thm:flag-chain}(1)
depends only on the levels that can witness a shared subspace.

\begin{corollary}\label{cor:one-letter}
Let $K$ be a field.
\begin{enumerate}[label=(\alph*)]
\item In the setting of \cref{prop:shared-flags}(a) put $m_c=\min(J_c\cup\{n_c\})$ for
$c\in\nset p$. Then
$\bigl(\sum_{i\in\nset m}b_i\bigr)\prod_{c\in\nset p}m_c\le\rank M\cdot\prod_{c\in\nset p}n_c$.
\item If moreover $0<\delta<1/2$ and, for every $c\in\nset p$, $n_c\ge2$ and
$J_c=\{a\in\{1,\dots,n_c-1\}:\delta n_c\le a\le(1-\delta)n_c\}$, then
$\delta^p\sum_{i\in\nset m}b_i\le\rank M$.
\item In the setting of \cref{thm:flag-chain}(1) put $J'_c=\{a\in J_c:n_c-a\in J_c\}$ and
$m'_c=\min(J'_c\cup\{n_c\})$. Then
$\bigl(\prod_{c\in\nset p}\cbeta{n_c}{J'_c}\bigr)\sum_{i\in\nset m}b_i\le\rank M$ and
$\bigl(\sum_{i\in\nset m}b_i\bigr)\prod_{c\in\nset p}m'_c\le\rank M\cdot\prod_{c\in\nset p}n_c$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Let $a\in J_c$, so $1\le a<n_c$. A word $w$ of length one satisfies $a<n_c\lc(w,a)$ if and
only if $\lc(w,a)=1$, that is $w_0<a$. Hence $w\in\TW(n_c,1,J_c)$ if and only if $w_0<m_c$, so
$\card{\TW(n_c,1,J_c)}=m_c$, and (a) is \cref{prop:shared-flags}(a) at $\ell=1$.

(b) Every element of $J_c$ is at least $\delta n_c$, and $n_c\ge\delta n_c$, so $m_c\ge\delta n_c$
and $\delta^p\prod_cn_c\le\prod_cm_c$. Part (a) and division by $\prod_cn_c>0$ give the claim.

(c) If $i<j$ and $M_{ij}\ne0$, then (ii) of \cref{thm:flag-chain}(1) gives $c$ and $a,a'\in J_c$
with $P^c_j(a)=Q^c_i(a')$, and $a+a'=n_c$ by the first step of the proof of \cref{lem:tensor-zero};
so $a,a'\in J'_c$. The flag pairs restricted to $J'_c\subseteq J_c$ are flag pairs on $J'_c$ and
satisfy (ii) with $J'_c$ in place of $J_c$, and \cref{thm:flag-chain}(1) and part (a) give the two
bounds.
\end{proof}

With complete flags, $J_c=\{1,\dots,n_c-1\}$, parts (1) and (2) of \cref{thm:flag-chain} give
$\sum_ib_i/\prod_cn_c\le\rank M$. This factor is attained.

\begin{proposition}\label{prop:cyclic-flags}
Let $K$ be a field, $p\in\N$, $n_c\ge2$ and $J_c=\{1,\dots,n_c-1\}$ for $c\in\nset p$, let
$T=\prod_{c\in\nset p}\nset{n_c}$ and $m=\card T$. There is a bijection $i\mapsto k^i$ from $\nset
m$ onto $T$ with the following property. For $i\in\nset m$ and $c\in\nset p$ let $P^c_i(a)$ be the
span of the unit vectors $e_l$ of $K^{n_c}$ with $(l-k^i_c)\bmod n_c<a$ and $Q^c_i(a)$ the span of
the other unit vectors. Then every $(P^c_i,Q^c_i)$ is a flag pair on $J_c$ in $K^{n_c}$, the
all-ones matrix $M\in K^{\nset m\times\nset m}$, a block matrix with $b_i=1$ for all $i$, satisfies
(i) and (ii) of \cref{thm:flag-chain}(1), $\rank M=1$, and
$\bigl(\prod_{c\in\nset p}\cbeta{n_c}{J_c}\bigr)\sum_{i\in\nset m}b_i=1$.
\end{proposition}

\begin{proof}
For $a\le n_c$ exactly $a$ indices $l$ have $(l-k^i_c)\bmod n_c<a$, and these sets grow with $a$;
so $(P^c_i,Q^c_i)$ is a flag pair. The diagonal blocks of $M$ are $(1)$. Let $i\ne j$; then
$k^i_c\ne k^j_c$ for some $c$, and $d=(k^j_c-k^i_c)\bmod n_c$ lies in $J_c$. An index $l$ has
$(l-k^j_c)\bmod n_c<n_c-d$ if and only if $(l-k^i_c)\bmod n_c\ge d$, so
$P^c_j(n_c-d)=Q^c_i(d)$, which gives (ii). By \cref{thm:flag-chain}(2),
$\prod_c\cbeta{n_c}{J_c}=\prod_cn_c^{-1}$, and $\sum_ib_i=m=\prod_cn_c$, so the product is $1$.
Finally $\rank M\le1$ as all columns are equal, and $\rank M\ge1$ by \cref{thm:flag-chain}(1).
\end{proof}

%% file: sections/bridge.tex

This section turns the finite statements of \cref{prop:shared-flags}(a), (b) into the bounds in
terms of $\cbeta nJ$. By \cref{prop:multinomial}, for every $\varepsilon>0$ the proportion of
threshold words exceeds $\cbeta nJ-\varepsilon$ at all large lengths; this proves
\cref{thm:flag-chain}(1) and \cref{prop:shared-flags}(c). We then evaluate $\cbeta nJ$ for complete
flags, which gives \cref{thm:flag-chain}(2) and \cref{prop:shared-flags}(d), bound it on central
levels (\cref{thm:flag-chain}(3)), and compute it at the two levels used for $H_h$ in
\cref{sec:inner} (\cref{lem:sheppard}).

\subsection{The proportion of threshold words}\label{sec:flags-limit}

\begin{proposition}\label{prop:multinomial}
Let $n\in\N$ with $n\ne0$, let $J\subseteq\N$ be finite with $a\le n$ for all $a\in J$, and let
$\varepsilon>0$. Then there is $\ell_0$ such that for all $\ell\ge\ell_0$
\[
\cbeta nJ-\varepsilon<\card{\TW(n,\ell,J)}/n^\ell .
\]
\end{proposition}

\begin{proof}
Let $U\subseteq\R^n$ be the set of $x$ with $\sum_{k<a}(x_k-\mean x)>0$ for all $a\in J$, so that
$\cbeta nJ=\gam n(U)$; it is open, as a finite intersection of sets $\{f>0\}$ with $f$ continuous.
For a word $w$ of length $\ell$ over $\nset n$ let
\[
Y(w)_k=(\sqrt\ell)^{-1}\sum_{t\in\nset\ell}\bigl(\ind{w_t=k}-n^{-1}\bigr)\qquad(k\in\nset n),
\]
with $(\sqrt0)^{-1}=0$, and let $\mu_\ell$ be the law of $Y(w)$ for $w$ uniform among the $n^\ell$
words. For $\ell\ne0$ the coordinates of $Y(w)$ sum to $0$ and
$\sum_{k<a}Y(w)_k=(\sqrt\ell)^{-1}(\lc(w,a)-\ell a/n)$ for $a\le n$, so $Y(w)\in U$ if and only
if $w\in\TW(n,\ell,J)$, and $\mu_\ell(U)=\card{\TW(n,\ell,J)}/n^\ell$.

The vector $Y(w)$ is $(\sqrt\ell)^{-1}$ times a sum of $\ell$ independent copies of
$e_j-n^{-1}\one$, $j$ uniform in $\nset n$, which has mean $0$ and covariance
$n^{-1}(I-n^{-1}\one\one^\top)=C_n^2$, where $C_nx=n^{-1/2}(x-\mean x\one)$ is symmetric. By the
multivariate central limit theorem (through the characteristic function of $\mu_\ell$, which is
the $\ell$-th power of that of one letter, and Lévy's continuity theorem), $\mu_\ell$ converges
weakly to the centred Gaussian law with covariance $C_n^2$, which is $(C_n)_*\gam n$. Since
$\sum_{k<a}((C_nx)_k-\overline{C_nx})=n^{-1/2}\sum_{k<a}(x_k-\mean x)$, we have $C_n^{-1}(U)=U$,
and the portmanteau theorem for the open set $U$ gives
$\liminf_\ell\mu_\ell(U)\ge\gam n(U)=\cbeta nJ>\cbeta nJ-\varepsilon$. Hence
$\mu_\ell(U)>\cbeta nJ-\varepsilon$ for all large $\ell$, which for $\ell\ne0$ is the claim.
\end{proof}

\begin{proof}[Proof of \cref{thm:flag-chain}(1)]
Let $\beta_c=\cbeta{n_c}{J_c}\ge0$, $s=\sum_ib_i$ and $\varepsilon>0$. Since $n_c\ge2$ and
$a\le n_c$ for $a\in J_c$, \cref{prop:multinomial} applies to each of the finitely many colours;
take one $\ell$ with $\beta_c-\varepsilon<\card{\TW(n_c,\ell,J_c)}/n_c^\ell$ for all $c$. As the
right side is nonnegative, $\max(\beta_c-\varepsilon,0)\le\card{\TW(n_c,\ell,J_c)}/n_c^\ell$, and
multiplying over $c$,
\[
\Bigl(\prod_c\max(\beta_c-\varepsilon,0)\Bigr)s\le
\frac{\prod_c\card{\TW(n_c,\ell,J_c)}}{\prod_cn_c^\ell}\,s\le\rank M,
\]
the last step by \cref{prop:shared-flags}(a) divided by $\prod_cn_c^\ell>0$. The left side is a
continuous function of $\varepsilon\in\R$ and equals $(\prod_c\beta_c)s$ at $\varepsilon=0$, as
$\beta_c\ge0$; letting $\varepsilon\to0^+$ gives $(\prod_c\beta_c)s\le\rank M$.
\end{proof}

\begin{proof}[Proof of \cref{prop:shared-flags}(c)]
Write $\beta=\cbeta nJ$. If $n=0$, no $a$ satisfies $1\le a<n$, so $J=\emptyset$; then
$\TW(0,0,\emptyset)$ consists of the empty word, (b) at $\ell=0$ gives $\Hf(G;K)\le1$, and
$\beta=1$, since the event of \cref{def:centred-sum} for $J=\emptyset$ is all of $\R^n$. Let $n\ge1$
and $0<\varepsilon<\beta$. Since $n\ne0$ and $a\le n$ for $a\in J$,
\cref{prop:multinomial} gives $\ell$ with $\beta-\varepsilon<\card{\TW(n,\ell,J)}/n^\ell$. The left
side is positive, so $\TW(n,\ell,J)\ne\emptyset$, and \cref{prop:shared-flags}(b) gives
\[
\Hf(G;K)\le\frac{n^\ell}{\card{\TW(n,\ell,J)}}
=\Bigl(\frac{\card{\TW(n,\ell,J)}}{n^\ell}\Bigr)^{-1}\le(\beta-\varepsilon)^{-1}.
\]
Letting $\varepsilon\to0^+$ gives $\Hf(G;K)\le\beta^{-1}$.
\end{proof}

\subsection{The complete flag}\label{sec:bridge-complete}

Vysotsky and Zaporozhets record that the trajectory of a continuously distributed one-dimensional
random walk lies above the line from $(0,0)$ to $(n,S_n)$ with probability $1/n$, as a consequence of
their Lemma~2 \cite[p.~16]{VysotskyZaporozhets2017}. We prove part (2) of \cref{thm:flag-chain}
by the cyclic minimum.

\begin{proof}[Proof of \cref{thm:flag-chain}(2)]
Fix $n\ge2$, read indices in $\nset n$ cyclically, and put $S_d(x)=\sum_{l<d}(x_l-\mean x)$ for
$x\in\R^n$ and $d\in\nset n$. Then $S_0=0$ and $S_{e+1}=S_e+x_e-\mean x$ for every $e\in\nset n$,
also for $e=n-1$, since the centred coordinates sum to $0$. For the cyclic shift
$(R_cx)_l=x_{l+c}$, which permutes the coordinates and preserves $\mean x$, induction on $d$ gives
$S_d(R_cx)=S_{d+c}(x)-S_c(x)$. Let $E_c$ be the open set of $x$ at which $d\mapsto S_d(x)$ takes
its minimum at $c$ and only there. Then $E_0$ is the event of \cref{def:centred-sum} for
$J=\{1,\dots,n-1\}$, the identity gives $R_c^{-1}(E_0)=E_c$, and $\gam n(E_c)=\gam n(E_0)$ because
$\gam n$ is invariant under permutations of the coordinates. For $0\le d<d'<n$ the functional
$S_d-S_{d'}$ takes the value $(d'-d)/n-1\ne0$ at the unit vector $e_d$, so the ties
$\{S_d=S_{d'}\}$ are proper hyperplanes and have measure zero. Hence the sets $E_c$ are pairwise
disjoint and cover $\R^n$ up to a null set, and
$1=\sum_{c\in\nset n}\gam n(E_c)=n\,\gam n(E_0)=n\,\cbeta n{\{1,\dots,n-1\}}$.
\end{proof}

\begin{proof}[Proof of \cref{prop:shared-flags}(d)]
Every $a\in J=\{1,\dots,n-1\}$ satisfies $1\le a<n$, and $\cbeta nJ=1/n>0$ by
\cref{thm:flag-chain}(2); so \cref{prop:shared-flags}(c) gives $\Hf(G;K)\le n$.
\end{proof}

\subsection{Central levels}\label{sec:bridge-central}

\begin{proof}[Proof of \cref{thm:flag-chain}(3)]
Fix $0<\delta<1/2$ and $n\ge2$. If $J_\delta=\emptyset$, then $\cbeta n{J_\delta}=1\ge\frac34\Phibar(4\delta^{-3/2})$.
When $J_\delta\ne\emptyset$, put $A=\min J_\delta$, so that $\delta n\le A<n$. Let $\omega$ have law $\Pn n$, the
product of $n$ standard Gaussian laws, whose image in Euclidean space is $\gam n$; write $S(A,a)=\sum_{A\le l<a}\omega_l$
and $S_a=S(0,a)$, so that the centred sum at a level $a\le n$ is $S_a-(a/n)S_n$. Let $E$ be the event
$S_A>(4/\delta)\sqrt n$ and $F$ the event $\max_{A\le a\le n}\abs{S(A,a)}>2\sqrt n$. On $E\setminus F$ every
$a\in J_\delta$ has $A\le a<n$, and with $s=\sqrt n$ and $p=a/n\in[\delta,1-\delta]$ we have
$S_a\ge S_A-2s>(4/\delta-2)s>0$ and $\abs{S_n-S_a}\le4s$, so
$S_a-pS_n=(1-p)S_a-p(S_n-S_a)>(4-2\delta)s-4(1-\delta)s=2\delta s>0$. As $S_A$ is Gaussian with variance
$A\ge\delta n$, $\Pn n(E)=\Phibar((4/\delta)\sqrt{n/A})\ge\Phibar(4\delta^{-3/2})$. Kolmogorov's maximal inequality
$t^2\,\Pn n(\max_{A\le a\le n}\abs{S(A,a)}>t)\le n-A$ for $t>0$, proved by splitting at the least $a$ with
$\abs{S(A,a)}>t$ and negating the coordinates $l\ge a$, gives $\Pn n(F)\le(n-A)/(4n)\le1/4$. Since $E$ depends only
on the coordinates $l<A$ and $F$ only on those $l\ge A$,
\[
\cbeta n{J_\delta}\ge\Pn n(E)\,\Pn n(F^{\,c})\ge\tfrac34\,\Phibar(4\delta^{-3/2}).\qedhere
\]
\end{proof}

\subsection{The plane angle}\label{sec:inner-angle}

For two standard Gaussian variables with correlation $\rho$, Sheppard's formula gives the
probability $\frac12-\frac{\arccos\rho}{2\pi}$ that both are nonpositive
\cite[Section~5.2, p.~120, and Section~11.1, p.~332]{ODonnell2014}. The next lemma computes the
probability that the two centred partial sums at the levels $1$ and $h+1$ are both positive; we
prove it through the Gaussian measure of a plane sector.

\begin{lemma}\label{lem:sheppard}
For every $h\in\N$ with $h\ge1$,
\[
\cbeta{h+2}{\{1,h+1\}}=\frac14+\frac{\arcsin(1/(h+1))}{2\pi}=\beta_h.
\]
\end{lemma}

\begin{proof}
Let $n=h+2$ and, for $a\le n$, let $\lambda_a\in\R^n$ have coordinates
$(\lambda_a)_k=\ind{k<a}-a/n$. Then $\langle\lambda_a,x\rangle=\sum_{k<a}(x_k-\mean x)$, and since
$\sum_k(\lambda_b)_k=0$, $\langle\lambda_a,\lambda_b\rangle=a-ab/n$ for $a\le b\le n$. So the two
centred sums have covariances
\[
\nrm{\lambda_1}^2=\nrm{\lambda_{h+1}}^2=\frac{h+1}{h+2},\qquad
\langle\lambda_1,\lambda_{h+1}\rangle=\frac1{h+2},\qquad
c=\frac{\langle\lambda_1,\lambda_{h+1}\rangle}{\nrm{\lambda_1}\,\nrm{\lambda_{h+1}}}=\frac1{h+1}.
\]
Let $\alpha=\arccos c\in(0,\pi)$, $u=\lambda_1/\nrm{\lambda_1}$ and
$w=(\lambda_{h+1}/\nrm{\lambda_{h+1}}-cu)/\sin\alpha$. Then $u,w$ are orthonormal, the map
$q(x)=(\langle u,x\rangle,\langle w,x\rangle)$ takes $\gam n$ to $\gam2$ (compare characteristic
functions), and the event of \cref{def:centred-sum} is $q^{-1}(S_\alpha)$ with
$S_\alpha=\{y\in\R^2:y_0>0,\ y_0\cos\alpha+y_1\sin\alpha>0\}$. In polar coordinates
$y=(\rho\cos\theta,\rho\sin\theta)$, $\theta\in(-\pi,\pi)$, the sector $S_\alpha$ is
$\alpha-\pi/2<\theta<\pi/2$, of angle $\pi-\alpha$, and $\gam2$ has density
$(2\pi)^{-1}\rho e^{-\rho^2/2}$ with $\int_0^\infty\rho e^{-\rho^2/2}\,d\rho=1$; hence
$\gam2(S_\alpha)=(\pi-\alpha)/(2\pi)$, which is $1/4+\arcsin(1/(h+1))/(2\pi)$ as
$\arccos c=\pi/2-\arcsin c$.
\end{proof}

%% file: sections/inner.tex

This section attaches to every vertex of $H_h$, over a field of characteristic two, a flag pair at
two levels such that \cref{prop:shared-flags} applies, and proves parts (i) to (iii) of
\cref{thm:inner-product} and \cref{cor:inner-haemers}.

\subsection{Two levels for the inner-product game}\label{sec:inner-flags}

Fix $h\ge1$ and a field $F$ of characteristic two, and put $n=h+2$ and $J=\{1,h+1\}$, so that
$1\le a<n$ for $a\in J$. Bits are added in $\Ftwo$, and an element of $\Ftwo$ is read in $F$ through
the ring homomorphism $\Ftwo\to F$, which exists because $F$ has characteristic two; this cast is
not the real sign $(-1)^x$. For $x\in\pmone$ let $\bit x\in\Ftwo$ be defined by $x=(-1)^{\bit x}$,
so $\bit1=0$ and $\bit{(-1)}=1$. For a vertex $(r,s,a,b)$ of $G_h$ the relation $ab=(-1)^{r\cdot s}$
reads $\bit b=\bit a+r\cdot s$, and two signs $x\ne y$ in $\pmone$ satisfy $\bit y=\bit x+1$.

Index the coordinates of $F^n$ by $0,1,\dots,h+1$. For $r,s\in\Ftwo^h$ and $u,t\in\Ftwo$ put
\[
p(r,u)=(1,u,r_0,\dots,r_{h-1}),\qquad
\varphi_{s,t}(x)=t\,x_0+x_1+\sum_{i<h}s_ix_{i+2}.
\]
Then $\varphi_{s,t}(p(r,u))=t+u+r\cdot s$, $p(r,u)\ne0$ by its coordinate $0$, and $\varphi_{s,t}$
is onto (its value at $c$ times the unit vector of coordinate $1$ is $c$), so
$\dim\ker\varphi_{s,t}=h+1$. If a linear form $\varphi$ has $\varphi(p)\ne0$, then
$F^n=Fp\oplus\ker\varphi$: write $x=cp+(x-cp)$ with $c=\varphi(x)/\varphi(p)$, and note that
$\varphi(cp)=0$ forces $c=0$.

For a vertex $w=(r,s,a,b)$ of $G_h$ define the subspaces
\[
\begin{array}{c|cc}
 & 1 & h+1\\\hline
P_w & Fp(r,\bit a) & \ker\varphi_{s,\bit b}\\
Q_w & \ker\varphi_{s,\bit b+1} & Fp(r,\bit a+1)
\end{array}
\]
at the two levels. Outside $J$ the values are immaterial; to agree with \cref{def:flag-pair}, which
asks for maps on all of $\N$, we use the entries of the second column at every level other than
$1$. Then $(P_w,Q_w)$ is a flag pair on $J$ in $F^n$. Indeed $1\ne h+1$ as $h\ge1$, and the
dimensions are $1$, $h+1=n-1$ for $P_w$ and $h+1=n-1$, $1=n-(h+1)$ for $Q_w$. By
$\bit b=\bit a+r\cdot s$,
\[
\varphi_{s,\bit b}(p(r,\bit a))=0,\quad\varphi_{s,\bit b+1}(p(r,\bit a+1))=0,\quad
\varphi_{s,\bit b+1}(p(r,\bit a))=1,\quad\varphi_{s,\bit b}(p(r,\bit a+1))=1.
\]
The first two give $P_w(1)\subseteq P_w(h+1)$ and $Q_w(h+1)\subseteq Q_w(1)$; the last two give
$P_w(1)\oplus Q_w(1)=F^n$ and $P_w(h+1)\oplus Q_w(h+1)=F^n$ by the splitting above.

Let $w\ne w'$ be non-adjacent in $H_h$; then $w$ and $w'$ conflict in $G_h$. If $r_w=r_{w'}=r$ and
$a_w\ne a_{w'}$, then $\bit a_{w'}=\bit a_w+1$ and $P_{w'}(1)=Fp(r,\bit a_w+1)=Q_w(h+1)$. If
$s_w=s_{w'}=s$ and $b_w\ne b_{w'}$, then $P_{w'}(h+1)=\ker\varphi_{s,\bit b_w+1}=Q_w(1)$. So the
sharing hypothesis of \cref{prop:shared-flags} holds for $H_h$, with $(a,a')=(1,h+1)$ for a row
conflict and $(h+1,1)$ for a column conflict.

\subsection{Proof of parts (i) to (iii)}\label{sec:inner-proof}

We prove \cref{thm:inner-product}(i)--(iii). Let $h\ge1$ and let $F$ be a field of characteristic
two. Part (i) is \cref{cor:capacity-haemers} for the graph $H_h$.

(ii) By \cref{sec:inner-flags}, the flag pairs $(P_w,Q_w)$ on $J=\{1,h+1\}$ in $F^{h+2}$, one for
each vertex $w$ of $H_h$, satisfy the hypotheses of \cref{prop:shared-flags} with $n=h+2$. By
\cref{lem:sheppard}, $\cbeta{h+2}J=\beta_h$, and $\beta_h\ge1/4>0$ because $\arcsin(1/(h+1))\ge0$.
So \cref{prop:shared-flags}(c) gives $\Hf(H_h;F)\le\beta_h^{-1}$.

(iii) Since $\card{V(G_h)}=2^{2h+1}$ (\cref{sec:conflict}) and $\compl{G_h}=H_h$,
\cref{prop:duality} for $G_h$ and (ii) give
\[
2^{2h+1}\le\Hf(G_h;F)\,\Hf(H_h;F)\le\Hf(G_h;F)\,\beta_h^{-1},
\]
where the second step multiplies (ii) by $\Hf(G_h;F)\ge0$ (the remark after
\cref{def:representation}). Multiplying by $\beta_h>0$ gives $2^{2h+1}\beta_h\le\Hf(G_h;F)$. Parts
(iv) to (viii) are proved in \cref{sec:theta}.

At lengths below $h+2$ the threshold words of the proof of (ii) can be counted exactly.

\begin{corollary}\label{cor:inner-words}
Let $h\ge1$, $1\le\ell<h+2$ and let $F$ be a field of characteristic two. Then
$\Hf(H_h;F)\le(h+2)^\ell/\bigl((h+1)^\ell-h^\ell\bigr)$.
\end{corollary}

\begin{proof}
Let $n=h+2$ and let $w$ be a word of length $\ell<n$. Then $\ell<n\lc(w,1)$ if and only if some
letter is $0$, and $\ell(n-1)<n\lc(w,n-1)$ if and only if $\lc(w,n-1)=\ell$, that is, no letter is
$n-1$, since $n(\ell-1)\le\ell(n-1)$. So $\TW(n,\ell,\{1,h+1\})$ consists of the words over
$\nset{n-1}$ that contain the letter $0$; there are $(h+1)^\ell-h^\ell>0$ of them, and
\cref{prop:shared-flags}(b) with the flag pairs of \cref{sec:inner-flags} gives the bound.
\end{proof}

The bound (iii) holds over fields of characteristic two; \cref{thm:sign-matrix}(c) gives a lower
bound over every field, and the next corollary compares the two.

\begin{corollary}\label{cor:inner-haemers}
For every $h\in\N$ and every field $F$, $7\cdot2^{2h+1}/24\le\Hf(G_h;F)$. For every $h\ge3$,
\[
2^{2h+1}\Bigl(\frac14+\frac{\arcsin(1/(h+1))}{2\pi}\Bigr)<\frac{7\cdot2^{2h+1}}{24}.
\]
\end{corollary}

\begin{proof}
The first bound is \cref{thm:sign-matrix}(c) with $\card R\card S=2^{2h}$. For the second it
suffices that $\arcsin(1/(h+1))<\pi/12$, since $1/4+1/24=7/24$ and $2^{2h+1}>0$. As $1/(h+1)$ and
$\pi/12$ lie in $[-1,1]$ and $[-\pi/2,\pi/2]$, this is $1/(h+1)<\sin(\pi/12)$, and it holds because
$1/(h+1)\le1/4$ while the cubic bound $\sin x>x-x^3/6$ for $x>0$, at $x=\pi/12$ with
$157/600<x\le1/3$ (from $3.14<\pi\le4$), gives $\sin x>53x/54>1/4$.
\end{proof}

%% file: sections/theta.tex

This section proves \cref{prop:alpha-two}, parts (iv) to (viii) of \cref{thm:inner-product} and \cref{prop:theta-lower}.
Throughout, $N=2^h$, and the values of $\chi_h$ and the answers $a_v,b_v$ of a vertex $v$ are read
as the real numbers $\pm1$; thus $b_v=\chi_h(r_v,s_v)a_v$ for every vertex $v$ of $G_h$.

\subsection{Triangles and the independence number}\label{sec:theta-alpha}

\begin{proposition}\label{prop:alpha-two}
For every sign matrix $D$ on nonempty finite sets $R$ and $S$, $\alpha(\compl{G_D})=2$.
\end{proposition}

The case $D=\chi_h$ gives \cref{thm:inner-product}(iv), in the form $\alpha(H_h)=2$ for every
$h\in\N$.

\begin{proof}
Call a conflict between $v$ and $w$ a row conflict if $r_v=r_w$ and $a_v\ne a_w$, and a column conflict
if $s_v=s_w$ and $b_v\ne b_w$. For every sign matrix $D$, a vertex $v$ of $G_D$ is determined by
$(r_v,s_v,a_v)$, and also by $(r_v,s_v,b_v)$, since $a_vb_v=D(r_v,s_v)$. Hence two vertices with
$r_v=r_w$ and $a_v=a_w$ do not conflict: there is no row conflict, and $s_v=s_w$ would give $v=w$;
in the same way two vertices with $s_v=s_w$ and $b_v=b_w$ do not conflict.

So $G_D$ has no triangle. Let $v_1,v_2,v_3$ conflict pairwise. Two of the three conflicts have the
same type, and they share a vertex; number the vertices so that it is $v_1$. If $v_1v_2$ and $v_1v_3$
are row conflicts, then $r_2=r_3$, and $a_2,a_3$ both differ from $a_1$ in the two-element set
$\pmone$, so $a_2=a_3$ and $v_2,v_3$ do not conflict; two column conflicts are excluded in the same
way with $s$ and $b$. For square $D$ triangle-freeness is noted by Ramanathan, Kay, Murta and
Horodecki \cite[p.~2]{RamanathanKayMurtaHorodecki2014}.

Distinct elements of an independent set of $\compl{G_D}$ are not adjacent in $\compl{G_D}$, so
they conflict, and three of them would form a triangle of $G_D$; hence $\alpha(\compl{G_D})\le2$.
For $r\in R$ and $s\in S$ the two vertices $(r,s,1,D(r,s))$ and $(r,s,-1,-D(r,s))$ of the cell
$(r,s)$ are distinct and conflict, so they are independent in $\compl{G_D}$, and
$\alpha(\compl{G_D})\ge2$.
\end{proof}

\subsection{A Walsh estimate}\label{sec:theta-walsh}

Both bounds on the Lovász numbers below are certified by matrices built from three swap matrices
$\Row,\Col,\Cell$ (\cref{sec:theta-cert}): with the identity matrix, a positive semidefinite matrix
for the lower bound on $\vartheta(H_h)$, and with the all-ones matrix, a matrix $U$ for the upper
bound on $\vartheta(G_h)$.
Their quadratic forms are sums of squares of cell sums and of signed cell differences, and the
following estimate controls the signed part. Sums over $r$ and $s$ run over $\Ftwo^h$.

\begin{lemma}\label{lem:walsh}
Let $h\in\N$ and $N=2^h$. For every $q\colon\Ftwo^h\times\Ftwo^h\to\R$,
\[
\sum_r\Bigl(\sum_sq(r,s)\Bigr)^2+\sum_s\Bigl(\sum_r\chi_h(r,s)q(r,s)\Bigr)^2
\le\bigl(N+\sqrt N\bigr)\sum_r\sum_sq(r,s)^2.
\]
\end{lemma}

\begin{proof}
We have $\chi_h(r,s)^2=1$ and $\chi_h(r,s)\chi_h(r,s')=\chi_h(r,s+s')$, and summing over each
coordinate of $r$ separately gives $\sum_r\chi_h(r,t)=N\ind{t=0}$; hence
$\sum_r\chi_h(r,s)\chi_h(r,s')=N\ind{s=s'}$, and expanding the square,
$\sum_r(\sum_s\chi_h(r,s)y_s)^2=N\sum_sy_s^2$ for every $y\colon\Ftwo^h\to\R$.

Put $x_r=\sum_sq(r,s)$, $y_s=\sum_r\chi_h(r,s)q(r,s)$, $X=\sum_rx_r^2$, $Y=\sum_sy_s^2$ and
$Q=\sum_{r,s}q(r,s)^2$. Then $X+Y=\sum_{r,s}(x_r+\chi_h(r,s)y_s)\,q(r,s)$, so by the
Cauchy--Schwarz inequality on $\Ftwo^h\times\Ftwo^h$, with $\chi_h^2=1$,
\[
(X+Y)^2\le\sum_{r,s}\bigl(x_r+\chi_h(r,s)y_s\bigr)^2\cdot Q=(NX+NY+2T)\,Q,\qquad
T=\sum_rx_r\sum_s\chi_h(r,s)y_s.
\]
The Cauchy--Schwarz inequality over $r$ and the identity above give $T^2\le X\cdot NY$, hence
$2T\le\sqrt N(X+Y)$: this is clear if $T\le0$, and otherwise $(2T)^2\le4NXY\le N(X+Y)^2$.
Therefore $(X+Y)^2\le(N+\sqrt N)Q\,(X+Y)$, and dividing by $X+Y$ when it is positive gives the
claim; if $X+Y=0$ the claim holds as $Q\ge0$.
\end{proof}

\subsection{The certificates}\label{sec:theta-cert}

Let $V=V(G_h)$. Define $\Row,\Col,\Cell\in\R^{V\times V}$ by
\[
\Row_{vw}=\ind{r_v=r_w,\ a_v\ne a_w},\qquad\Col_{vw}=\ind{s_v=s_w,\ b_v\ne b_w},\qquad
\Cell_{vw}=\ind{r_v=r_w,\ s_v=s_w,\ a_v\ne a_w}.
\]
For $g\colon V\to\R$ and a cell $(r,s)$ let $C(r,s)=\sum g_v$ and $S(r,s)=\sum a_vg_v$, both sums
over the vertices $v$ with $(r_v,s_v)=(r,s)$, and write $g^\top Xg=\sum_{v,w}X_{vw}g_vg_w$. Then
\begin{equation*}
\begin{aligned}
g^\top\Row\,g&=\tfrac12\sum_r\Bigl[\Bigl(\sum_sC(r,s)\Bigr)^2-\Bigl(\sum_sS(r,s)\Bigr)^2\Bigr],&
g^\top\Cell\,g&=\tfrac12\sum_{r,s}\bigl(C(r,s)^2-S(r,s)^2\bigr),\\
g^\top\Col\,g&=\tfrac12\sum_s\Bigl[\Bigl(\sum_rC(r,s)\Bigr)^2-\Bigl(\sum_r\chi_h(r,s)S(r,s)\Bigr)^2\Bigr],&
\sum_vg_v^2&=\tfrac12\sum_{r,s}\bigl(C(r,s)^2+S(r,s)^2\bigr),
\end{aligned}
\end{equation*}
and $\sum_vg_v=\sum_{r,s}C(r,s)$. All four identities are cases of the following one: for a map
$\kappa$ from $V$ to a finite set $K$, $\tau,g\colon V\to\R$ and $\varepsilon\in\R$,
\[
\sum_{v,w}\ind{\kappa_v=\kappa_w}(1+\varepsilon\tau_v\tau_w)g_vg_w
=\sum_{k\in K}\Bigl[\Bigl(\sum_{\kappa_v=k}g_v\Bigr)^2+\varepsilon\Bigl(\sum_{\kappa_v=k}\tau_vg_v\Bigr)^2\Bigr],
\]
which follows by expanding the squares on the right. For signs, $\ind{a\ne a'}=\frac12(1-aa')$. So
$\Row_{vw}=\frac12\ind{r_v=r_w}(1-a_va_w)$, and the identity with $\kappa_v=r_v$, $\tau=a$,
$\varepsilon=-1$, after splitting each sum over $\{v:r_v=r\}$ by the value of $s_v$, gives the first
line. For $\Col$ take $\kappa_v=s_v$, $\tau=b$, $\varepsilon=-1$, and use $b_v=\chi_h(r_v,s_v)a_v$,
so that the vertices of the cell $(r,s)$ contribute $\chi_h(r,s)S(r,s)$ to $\sum_{s_v=s}b_vg_v$. For
$\Cell$ take $\kappa_v=(r_v,s_v)$, $\tau=a$, $\varepsilon=-1$. For the last identity take
$\kappa_v=(r_v,s_v)$, $\tau=a$, $\varepsilon=1$: two vertices of one cell with the same $a$ are
equal, so $\ind{\kappa_v=\kappa_w}(1+a_va_w)=2\ind{v=w}$.

The three matrices are symmetric, and each nonzero entry lies at a conflicting pair, a row conflict
for $\Row$ and $\Cell$ and a column conflict for $\Col$; in particular their diagonals vanish. Every
row of $\Row$ and of $\Col$ sums to $N$, and every row of $\Cell$ sums to $1$. Indeed, the two
vertices of a cell have opposite answers $a$, and also opposite answers $b$ since
$b=\chi_h(r,s)a$; so for fixed $v$ each of the $N$ cells $(r_v,s)$ contains exactly one $w$ with
$\Row_{vw}=1$, each of the $N$ cells $(r,s_v)$ exactly one $w$ with $\Col_{vw}=1$, and only the cell
of $v$ contains a $w$ with $\Cell_{vw}=1$, exactly one.

When $F$ has characteristic two and $h\ge8$, \cref{thm:inner-product}(vi) gives
$\Hf(H_h;F)<\vartheta(H_h)$. For $G_h$, part (b) of the next proposition gives the reverse
inequality over every field when $h\ge4$.

\begin{proposition}\label{prop:theta-lower}
Let $h\in\N$, $N=2^h$ and $c=2/(N+\sqrt N)$, and let $I$ be the identity matrix on $V(G_h)$.
\begin{enumerate}[label=(\alph*)]
\item The matrix $B=2^{-(2h+1)}\bigl(I-\Cell+c\,(\Row+\Col)\bigr)$ is positive semidefinite,
$\tr B=1$, $\sum_{v,w}B_{vw}=4/(1+2^{-h/2})$, and $4/(1+2^{-h/2})\le\vartheta(H_h)$.
\item $\alpha(G_h)\le\vartheta(G_h)\le2^{2h+1}(1+2^{-h/2})/4$, and if $h\ge4$, then
$\vartheta(G_h)<\Hf(G_h;F)$ for every field $F$.
\end{enumerate}
\end{proposition}

Matrices of the form $\one\one^\top+xA_G+yT$, with $A_G$ the adjacency matrix of the game graph
and $T$ the swap within a cell, are used by Ramanathan, Kay, Murta and Horodecki in the proof of
their Theorem~3 \cite[p.~4]{RamanathanKayMurtaHorodecki2014}. The matrix $U$ in the proof of (b)
combines the all-ones matrix with the swap matrices $\Row,\Col,\Cell$.

\begin{proof}
(a) Let $g\colon V\to\R$, with $C,S$ as above. By the four identities,
\[
2^{2h+1}g^\top Bg=\sum_{r,s}S(r,s)^2+\frac c2\Bigl[\sum_r\Bigl(\sum_sC\Bigr)^2+\sum_s\Bigl(\sum_rC\Bigr)^2\Bigr]
-\frac c2\Bigl[\sum_r\Bigl(\sum_sS\Bigr)^2+\sum_s\Bigl(\sum_r\chi_hS\Bigr)^2\Bigr].
\]
By \cref{lem:walsh} with $q=S$ the last bracket is at most
$(N+\sqrt N)\sum_{r,s}S(r,s)^2=(2/c)\sum_{r,s}S(r,s)^2$, so the first sum dominates the absolute
value of the negative term, and the remaining term is nonnegative as $c>0$. Hence $g^\top Bg\ge0$,
and as $I,\Row,\Col,\Cell$ are symmetric, $B$ is positive semidefinite. The diagonals of
$\Row,\Col,\Cell$ vanish, so $B_{vv}=2^{-(2h+1)}$, and $\card V=2^{2h+1}$; hence $\tr B=1$. By the
row sums, $\sum_wB_{vw}=2^{-(2h+1)}(1-1+2cN)$ for every $v$, so
\[
\sum_{v,w}B_{vw}=2cN=\frac{4N}{N+\sqrt N}=\frac4{1+2^{-h/2}},
\]
since $2^{-h/2}=(\sqrt N)^{-1}$. If $v\sim_{H_h}w$, then $v\ne w$ and $v,w$ do not conflict, so
$I_{vw}=0$ and the three swap matrices vanish at $(v,w)$; hence $B_{vw}=0$.

Thus $B$ is feasible in \cref{def:theta} for $H_h$, and its objective value belongs to the set whose
supremum defines $\vartheta(H_h)$. That set is bounded above by $\card V$. Indeed, a positive
semidefinite $B'=\sum_k\lambda_ku_ku_k^\top$, $\lambda_k\ge0$, satisfies
\[
(*)\qquad\sum_{v,w}M_{vw}B'_{vw}=\sum_k\lambda_ku_k^\top Mu_k\ge0
\]
for every $M$ with nonnegative quadratic form; for $M=\card VI-\one\one^\top$, whose form
$\card V\sum_vx_v^2-(\sum_vx_v)^2$ is nonnegative by the Cauchy--Schwarz inequality, this gives
$\sum_{v,w}B'_{vw}\le\card V\tr B'$. Hence $\vartheta(H_h)\ge\sum_{v,w}B_{vw}$.

(b) Put $z=N(N+\sqrt N)/2$. By the proof of part (a), every positive semidefinite $B'$ satisfies
$(*)$, and the set defining $\vartheta(G_h)$ is bounded above by $\card V$. For the first
inequality, $V$ contains $(0,0,1,1)$, so a single vertex is an independent set and
$\alpha=\alpha(G_h)\ge1$. Let $I'$ be an independent set of size $\alpha$, $u$ its indicator vector
and $B'=\alpha^{-1}uu^\top$. It is symmetric with $x^\top B'x=\alpha^{-1}(u^\top x)^2\ge0$,
$\tr B'=1$, and $B'_{vw}=0$ for $v\sim w$, since $v,w$ are not both in $I'$. Hence
$\alpha=\alpha^{-1}(\sum_vu_v)^2=\sum_{v,w}B'_{vw}\le\vartheta(G_h)$.

For the second inequality, put $U=\one\one^\top-N(\Row+\Col)+z\Cell$. If $v,w$ do not conflict (in
particular if $v=w$), the three swap matrices vanish at $(v,w)$, so $U_{vw}=1$. Let $g\in\R^V$ and
put $A=\sum_vg_v$, $P_1=\sum_r(\sum_sC)^2$, $P_2=\sum_s(\sum_rC)^2$, $Q_1=\sum_r(\sum_sS)^2$ and
$Q_2=\sum_s(\sum_r\chi_hS)^2$. The four identities and $z=\frac N2(N+\sqrt N)$ give
\[
z\nrm g^2-g^\top Ug=\Bigl(\tfrac N2P_1+\tfrac N2P_2-A^2\Bigr)
+\tfrac N2\Bigl((N+\sqrt N)\sum_{r,s}S^2-Q_1-Q_2\Bigr).
\]
The first bracket is nonnegative, because the Cauchy--Schwarz inequality over the $N$ values of
$r$, and of $s$, gives $A^2\le NP_1$ and $A^2\le NP_2$; the second is nonnegative by
\cref{lem:walsh} with $q=S$. So $zI-U$ has nonnegative quadratic form. Now let $B'$ be feasible in
the definition of $\vartheta(G_h)$. As $B'_{vw}=0$ for $v\sim w$ and $U_{vw}=1$ otherwise,
$\sum_{v,w}B'_{vw}=\sum_{v,w}U_{vw}B'_{vw}$, and $(*)$ gives
$0\le\sum_{v,w}(zI-U)_{vw}B'_{vw}=z-\sum_{v,w}B'_{vw}$. Since $z\ge0$, the supremum is at most
$z=N^2/2+N\sqrt N/2=2^{2h+1}(1+2^{-h/2})/4$.

Finally, for $h\ge6$, $2^{-h/2}\le1/8$, so
$\vartheta(G_h)\le\frac98\cdot\frac{2^{2h+1}}4=\frac{27\cdot2^{2h+1}}{96}
<\frac{28\cdot2^{2h+1}}{96}=\frac{7\cdot2^{2h+1}}{24}\le\Hf(G_h;F)$ by \cref{cor:inner-haemers}.
For $h=4$ and $h=5$ we use the first bound of \cref{cor:switched}(d) with $\epsilon=\delta$. For
$h=4$ let $\epsilon_r=(-1)^{r_0r_1+r_2r_3}$; then $\sum_s(-1)^{s_0s_1+s_2s_3+r\cdot s}=4\epsilon_r$,
so $\sum_{r,s}\epsilon_r\chi_4(r,s)\epsilon_s=64$ and
$\Hf(G_4;F)\ge(7\cdot256+3\cdot64)/12=496/3>160=2^9(1+2^{-2})/4\ge\vartheta(G_4)$. For $h=5$ let
$\epsilon=1$; then $\sum_r\chi_5(r,s)=32\ind{s=0}$, the sum is $32$, and
$\Hf(G_5;F)\ge(7\cdot1024+3\cdot32)/12=1816/3$, while $2^{-5/2}\le17/96$, as $\sqrt2\ge24/17$, gives
$\vartheta(G_5)\le2^{11}(1+17/96)/4=1808/3$.
\end{proof}

\subsection{Proof of parts (iv) to (viii)}\label{sec:theta-proof}

We complete the proof of \cref{thm:inner-product}. Let $h\ge1$ and let $F$ be a field of
characteristic two. Part (iv) was proved in \cref{sec:theta-alpha}, and part (v) is
\cref{prop:theta-lower}(a).

(vi) Let $h\ge8$ and $t=2^{h/2}$. Induction on $h$ gives $2.49(h+1)^2<2^h$: at $h=8$,
$2.49\cdot81<256$, and the step from $k$ to $k+1$ doubles the right side and multiplies the left
side by $(k+2)^2/(k+1)^2<2$. Hence $(3.15(h+1))^2<4\cdot2.49(h+1)^2<(2t)^2$ and
$\pi(h+1)<3.15(h+1)<2t$; with $\arcsin x\ge x$ for $0\le x\le1$ this gives
$1/(4t)<1/(2\pi(h+1))\le\arcsin(1/(h+1))/(2\pi)$, that is, $(1+2^{-h/2})/4<\beta_h$. Inverting the
positive sides, (ii) and (v) give
$\Hf(H_h;F)\le\beta_h^{-1}<4/(1+2^{-h/2})\le\vartheta(H_h)$.

(vii) By (i) and (ii), $\Theta(H_h)\le\Hf(H_h;F)\le\beta_h^{-1}$, and $\beta_h>1/4$ because
$\arcsin(1/(h+1))>0$, so $\beta_h^{-1}<4$. As $\alpha(G)\le\Theta(G)$ for every graph $G$, part (iv)
gives $2\le\Theta(H_h)$.

(viii) If $h\ge8$, then (i) and (vi) give $\Theta(H_h)\le\Hf(H_h;F)<\vartheta(H_h)$.

\begin{remark}\label{rem:approach-four}
For every $h\ge1$,
\[
\frac6{\pi(h+1)}\le4-\beta_h^{-1},\qquad0<4-\frac4{1+2^{-h/2}}\le4\cdot2^{-h/2},
\]
and both differences tend to $0$ as $h\to\infty$; so both bounds of \cref{thm:inner-product}(v)
and~(vii) approach $4$.
\end{remark}

\begin{proof}
$x=\arcsin(1/(h+1))$ satisfies
$1/(h+1)\le x\le\arcsin(1/2)=\pi/6$, so $\beta_h\le1/3$ and
$4-\beta_h^{-1}=(4\beta_h-1)\beta_h^{-1}=(2x/\pi)\beta_h^{-1}\ge6/(\pi(h+1))$; for $t>0$,
$4-4/(1+t)=4t/(1+t)$ lies in $(0,4t]$; and $x\to0$ and $2^{-h/2}\to0$.
\end{proof}

\subsection{A lower bound for the capacity}\label{sec:theta-capacity}

Let $\mathrm{Ci}_8(1,2)$ be the graph on $\Z/8$ in which distinct $i,j$ are adjacent if and only if
$j-i\in\{\pm1,\pm2\}$.

\begin{proposition}\label{prop:capacity-lower}
\begin{enumerate}[label=(\alph*)]
\item $H_1$ is isomorphic to $\mathrm{Ci}_8(1,2)$.
\item For every $h\ge1$, $12^{1/3}\le\Theta(H_h)$.
\end{enumerate}
\end{proposition}

De Boer, Buys and Zuiddam state the value $\alpha(\spow{\mathrm{Ci}_8(1,2)}3)=12$ as part of their
Theorem~6.9, where $\mathrm{Ci}_8(1,2)$ is the fraction graph $E_{8/3}$
\cite[p.~37]{DeBoerBuysZuiddam2024}.

\begin{proof}
(a) A vertex $(r,s,a,b)$ of $G_1$ is determined by $(r,s,\bit a)\in\Ftwo^3$, and two vertices
conflict if and only if they have equal $r$ and different $\bit a$, or equal $s$ and different
$\bit a+rs$. Let $\tau\colon\Z/8\to\Ftwo^3$ send $0,1,\dots,7$ to $(0,0,0)$, $(0,1,0)$, $(1,1,1)$,
$(1,0,1)$, $(0,0,1)$, $(0,1,1)$, $(1,1,0)$, $(1,0,0)$, as values of $(r,s,\bit a)$. Checking the
$64$ pairs shows that $\tau(i)$ and $\tau(j)$ conflict if and only if $i-j\in\{3,4,5\}$. So distinct
$i,j$ are adjacent in $H_1$ if and only if $j-i\in\{\pm1,\pm2\}$.

(b) Read the twelve words $000$, $775$, $747$, $652$, $624$, $361$, $511$, $306$, $455$, $230$,
$213$, $144$ over $\Z/8$ as vertices of $\spow{H_1}3$ through $\tau$. Checking the $66$ pairs shows
that any two of them have a position where their letters differ by $3$, $4$ or $5$ modulo $8$,
where the two vertices are distinct and not adjacent in $H_1$; so the twelve form an independent
set. The map $(r,s,a,b)\mapsto((r,0,\dots,0),(s,0,\dots,0),a,b)$ takes vertices of $G_1$ to
vertices of $G_h$, is injective and keeps conflicts in both directions, since the inner product of
the new inputs is $rs$; applied in each coordinate it carries the independent set into $\spow{H_h}3$.
Hence $\alpha(\spow{H_h}3)\ge12$, and as the terms defining $\Theta(H_h)$ are bounded by
$\card{V(H_h)}$, $\Theta(H_h)\ge\alpha(\spow{H_h}3)^{1/3}\ge12^{1/3}$.
\end{proof}

%% file: leanmap.tex
\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:inner-product}] \path{thm_inner_product}, \path{Statements.InnerProductConflictGraph}, \path{R0268}, \path{innerProductConflictGraph_bounds}, \path{cor_capacity_bounds}, \path{cor_capacity_lt_lovaszTheta}, \path{inv_beta_lt_four}, \path{indepNum_le_shannonCapacity}, in \path{P0043/Theorems.lean}, \path{B0114/Statements/Main.lean}, \path{B0114/Verify.lean}, \path{B0114/Main.lean}, \path{P0043/Capacity.lean}
\item[\cref{def:conflict}] \path{SignVertex}, \path{SignVertex.Conflict}, \path{conflictGraph}, \path{innerProductSign}, \path{SimpleGraph.compl_adj}, in \path{B0114/Statements/Main.lean}, \path{Mathlib/Combinatorics/SimpleGraph/Basic.lean}
\item[\cref{def:minrank}] \path{minrank}, in \path{B0114/Statements/Main.lean}
\item[\cref{def:representation}] \path{IsRepresentation}, \path{fractionalHaemers}, \path{isRepresentation_one}, \path{fractionalHaemers_nonneg}, \path{fractionalHaemers_le}, in \path{B0114/Statements/Main.lean}, \path{B0114/Haemers/Representation.lean}
\item[\cref{def:capacity}] \path{strongPow}, \path{shannonCapacity}, \path{SimpleGraph.indepNum}, \path{SimpleGraph.IsNIndepSet}, in \path{B0114/Statements/Main.lean}, \path{Mathlib/Combinatorics/SimpleGraph/Clique.lean}
\item[\cref{def:theta}] \path{lovaszTheta}, \path{Matrix.PosSemidef}, \path{Matrix.trace}, in \path{B0114/Statements/Main.lean}, \path{Mathlib/LinearAlgebra/Matrix/PosDef.lean}, \path{Mathlib/LinearAlgebra/Matrix/Trace.lean}
\item[\cref{cor:capacity-haemers}] \path{shannonCapacity_le_fractionalHaemers}, \path{indepNum_strongPow_mul_le}, \path{isRepresentation_one}, \path{fractionalHaemers_nonneg}, \path{fractionalHaemers_le}, \path{exists_mul_eq_rank}, \path{fractionalHaemers_le_minrank}, \path{exists_minrank}, in \path{B0114/Haemers/Representation.lean}, \path{B0114/Rank/Basic.lean}, \path{P0043/Values.lean}, \path{B0114/SignMatrix/Main.lean}
\item[\cref{prop:duality}] \path{card_mul_le_rank_mul_rank}, \path{fractionalHaemers_duality}, \path{le_iInf_mul_iInf}, \path{exists_mul_eq_rank}, in \path{B0114/Haemers/Representation.lean}, \path{B0114/Rank/Basic.lean}
\item[\cref{thm:sign-matrix}] \path{thm_sign_matrix}, \path{cor_minrank_card}, \path{Statements.SignMatrixConflictRank}, \path{R0267}, \path{conflictGraph_rank}, \path{signMatrixConflictRank}, \path{conflictGraphMinrank}, \path{exists_minrank}, \path{exists_normalized}, \path{sum_dite_subtype}, \path{conflict_or_eq_of}, \path{units_ne_neg}, \path{same_signs_entry}, \path{rank_bound_rowFirst}, \path{rank_bound_colFirst}, \path{card_eq_four}, \path{card_signVertex}, \path{fractionalHaemers_nonneg}, in \path{P0043/Theorems.lean}, \path{P0043/Conflict.lean}, \path{B0114/Statements/Main.lean}, \path{B0114/Verify.lean}, \path{B0114/Main.lean}, \path{B0114/SignMatrix/Main.lean}, \path{B0114/InnerProduct/Flags.lean}, \path{B0114/Haemers/Representation.lean}
\item[\cref{cor:switched}] \path{conflict_rank_weighted}, \path{weighted_rank_normalized}, \path{conflict_rank_switched}, \path{switchVertex}, \path{switchVertex_conflict_iff}, \path{switchVertex_eq_iff}, \path{indepNum_conflictGraph_strategies}, \path{strategySet}, \path{isIndepSet_strategySet}, \path{two_mul_card_strategySet}, \path{haemers_ge_switched}, \path{sum_switched_signVertex}, \path{haemers_ge_indepNum}, \path{minrank_ge_indepNum}, \path{exists_normalized}, \path{rank_bound_rowFirst}, \path{exists_minrank}, in \path{P0043/Switching.lean}, \path{B0114/SignMatrix/Main.lean}
\item[\cref{lem:generic}] \path{rank_le_rank_commutator}, \path{commutator}, \path{restrictRows}, \path{sum_rank_restrictRows_le}, \path{rank_add_rank_le_of_block}, \path{rank_sum_le}, \path{exists_submatrix_det_ne_zero}, \path{card_le_rank_of_det_ne_zero}, in \path{B0114/SignMatrix/Commutator.lean}, \path{B0114/Rank/Basic.lean}
\item[\cref{prop:three-block}] \path{three_block_rank_bound}, \path{three_block_rank_bound_aux}, \path{card_le_rank_of_mul_eq_one}, \path{ne_zero_of_map_ne_zero}, \path{commutator_mul}, \path{commutator_sub}, \path{commutator_eq_zero}, \path{commutator_commutator_eq_zero}, \path{rank_commutator_le}, \path{exists_mul_eq_rank}, \path{rank_map_le}, \path{rank_add_le}, \path{Matrix.rank_mul_ge}, \path{Matrix.rank_add_rank_le_card_of_mul_eq_zero}, \path{Matrix.rank_mul_le_left}, \path{Matrix.rank_mul_le_right}, in \path{B0114/SignMatrix/ThreeBlock.lean}, \path{B0114/SignMatrix/Commutator.lean}, \path{B0114/Rank/Basic.lean}, \path{Mathlib/LinearAlgebra/Matrix/Rank.lean}
\item[\cref{def:flag-pair}] \path{FlagPair}, in \path{B0114/Statements/Main.lean}
\item[\cref{def:centred-sum}] \path{centeredSumProbability}, in \path{B0114/Statements/Main.lean}
\item[\cref{thm:flag-chain}] \path{thm_flag_chain}, \path{Statements.FlagChainRank}, \path{R0269}, \path{flagChain_rank}, \path{flagChainRank}, \path{centeredSumProbability_nonneg}, \path{prod_mul_le_of_forall_pos}, \path{completeFlagProbability}, \path{centralRangeProbability}, in \path{P0043/Theorems.lean}, \path{B0114/Statements/Main.lean}, \path{B0114/Verify.lean}, \path{B0114/Main.lean}, \path{B0114/Flag/ChainRank.lean}, \path{B0114/Chain/CompleteFlag.lean}, \path{B0114/Gaussian/CentralRange.lean}
\item[\cref{lem:adapted}] \path{levelStart}, \path{levelEnd}, \path{levelStart_le}, \path{le_levelStart}, \path{levelStart_mem}, \path{lt_levelEnd}, \path{levelEnd_le}, \path{levelEnd_le_n}, \path{levelEnd_mem}, \path{levelStart_eq_of_mem}, \path{levelEnd_eq_of_mem}, \path{extP}, \path{extQ}, \path{levelSpace}, \path{finrank_extP}, \path{finrank_extQ}, \path{le_finrank_levelSpace}, \path{levelBasisVector}, \path{adaptedVector}, \path{levelBasisVector_repr}, \path{levelSpace_levelStart}, \path{adaptedVector_mem}, \path{adaptedVector_mem_P}, \path{adaptedVector_mem_Q}, \path{sum_lt_eq_zero}, \path{linearIndependent_adaptedVector}, \path{adaptedMatrix}, \path{isUnit_adaptedMatrix}, \path{mulVec_adaptedMatrix}, in \path{B0114/Flag/AdaptedBasis.lean}
\item[\cref{def:threshold-words}] \path{lowerCount}, \path{thresholdWords}, in \path{B0114/Flag/WordCount.lean}
\item[\cref{lem:tensor-zero}] \path{inv_mul_piKronecker_eq_zero}, \path{add_eq_of_P_eq_Q}, \path{inv_mul_adaptedMatrix_eq_zero}, \path{exists_lt_lt_of_mem_thresholdWords}, \path{piKronecker}, \path{piKronecker_apply}, \path{piKronecker_mul}, \path{inv_piKronecker}, in \path{B0114/InnerProduct/Flags.lean}, \path{B0114/Flag/AdaptedBasis.lean}, \path{B0114/Flag/WordCount.lean}, \path{B0114/Flag/BlockRank.lean}
\item[\cref{prop:shared-flags}] \path{sum_mul_prod_card_le}, \path{thresholdWords}, \path{sum_mul_card_le_rank_mul_card}, \path{piKronecker}, \path{piKronecker_apply}, \path{piKronecker_mul}, \path{piKronecker_one}, \path{piKronecker_inv_mul}, \path{piKronecker_mul_inv}, \path{inv_piKronecker}, \path{isUnit_piKronecker}, \path{det_ne_zero_of_blockTriangular}, \path{exists_mul_eq_rank}, \path{haemers_le_of_flags_words}, \path{cor_haemers_le_flags}, \path{cor_haemers_le_complete_flags}, \path{cor_haemers_le_flags_all}, \path{centeredSumProbability_empty}, \path{thm_flag_chain}, \path{inv_mul_piKronecker_eq_zero}, \path{adaptedMatrix}, \path{isUnit_adaptedMatrix}, \path{eventually_lt_card_thresholdWords}, \path{fractionalHaemers_le}, \path{FlagPair}, \path{centeredSumProbability}, in \path{B0114/Flag/WordCount.lean}, \path{B0114/Flag/BlockRank.lean}, \path{B0114/Chain/Triangular.lean}, \path{B0114/Rank/Basic.lean}, \path{P0043/Flags.lean}, \path{P0043/Words.lean}, \path{P0043/Theorems.lean}, \path{B0114/InnerProduct/Flags.lean}, \path{B0114/Flag/AdaptedBasis.lean}, \path{B0114/Flag/MultinomialLimit.lean}, \path{B0114/Haemers/Representation.lean}, \path{B0114/Statements/Main.lean}
\item[\cref{cor:one-letter}] \path{rank_ge_one_letter}, \path{rank_ge_central_one_letter}, \path{card_thresholdWords_one}, \path{rank_ge_paired_levels}, \path{restrictFlag}, \path{pairedLevels}, \path{sum_mul_prod_card_le}, \path{thresholdWords}, \path{lowerCount}, \path{add_eq_of_P_eq_Q}, \path{thm_flag_chain}, in \path{P0043/Words.lean}, \path{B0114/Flag/WordCount.lean}, \path{B0114/Flag/AdaptedBasis.lean}, \path{P0043/Theorems.lean}
\item[\cref{prop:cyclic-flags}] \path{cyclicFamily_attains}, \path{cyclicFamily_share}, \path{cyclicFamily}, \path{cyclicFlag}, \path{cyclicSet}, \path{card_cyclicSet}, \path{cyclicSet_mono}, \path{cyclicSet_eq_compl}, \path{onesMatrix}, \path{thm_flag_chain}, in \path{P0043/Cyclic.lean}, \path{P0043/Theorems.lean}
\item[\cref{prop:multinomial}] \path{eventually_lt_card_thresholdWords}, \path{uniformMeasure}, \path{uniformMeasure_apply_finset}, \path{isProbabilityMeasure_uniformMeasure}, \path{integral_uniformMeasure}, \path{real_inner_eq_sum}, \path{card_filter_val_lt}, \path{tendsto_mean_exp_pow}, \path{wordVector}, \path{wordLaw}, \path{inner_wordVector}, \path{charFun_wordLaw}, \path{sum_wordVector}, \path{sum_filter_wordVector}, \path{wordVector_mem_iff}, \path{centering}, \path{centering_apply}, \path{inner_centering}, \path{norm_centering_sq}, \path{charFun_map_centering}, \path{chainSet}, \path{isOpen_chainSet}, \path{sum_sub_mean_eq_zero}, in \path{B0114/Flag/MultinomialLimit.lean}, \path{B0114/Chain/Coordinate.lean}
\item[\cref{lem:sheppard}] \path{centeredSumProbability_innerProduct}, \path{levelVector}, \path{inner_levelVector}, \path{sum_levelVector}, \path{inner_levelVector_levelVector}, \path{norm_eq_one_of_inner_self}, \path{measurable_euclidean_apply}, \path{planeProjection}, \path{planeProjection_apply_zero}, \path{planeProjection_apply_one}, \path{map_planeProjection_stdGaussian}, \path{stdGaussian_plane_apply}, \path{gaussianPDF_mul_gaussianPDF}, \path{hasDerivAt_neg_exp_neg_sq_div_two}, \path{tendsto_neg_exp_neg_sq_div_two}, \path{integral_mul_exp_neg_sq_div_two}, \path{lintegral_mul_exp_neg_sq_div_two}, \path{mem_sector_iff}, \path{stdGaussian_sector}, \path{real_inner_eq_sum}, \path{centeredSumProbability}, in \path{B0114/InnerProduct/CapacityBound.lean}, \path{B0114/Gaussian/Orthant.lean}, \path{B0114/Flag/MultinomialLimit.lean}, \path{B0114/Statements/Main.lean}
\item[\cref{cor:inner-words}] \path{haemers_compl_le_words}, \path{card_thresholdWords_ends}, \path{mem_thresholdWords_ends}, \path{fractionalHaemers_compl_le}, in \path{P0043/InnerWords.lean}, \path{B0114/InnerProduct/Flags.lean}
\item[\cref{cor:inner-haemers}] \path{cor_inner_product_haemers}, \path{arcsin_lt_pi_div_twelve}, \path{cor_inner_product_haemers_gt}, \path{conflictGraphMinrank}, \path{card_signVertex_eq}, \path{Real.sin_gt_sub_cube}, \path{Real.arcsin_lt_iff_lt_sin}, \path{Real.pi_gt_d2}, in \path{P0043/Conflict.lean}, \path{B0114/SignMatrix/Main.lean}, \path{B0114/InnerProduct/LovaszNumber.lean}, \path{Mathlib/Analysis/SpecialFunctions/Trigonometric/Bounds.lean}, \path{Mathlib/Analysis/SpecialFunctions/Trigonometric/Inverse.lean}, \path{Mathlib/Analysis/Real/Pi/Bounds.lean}
\item[\cref{prop:alpha-two}] \path{indepNum_compl_conflictGraph_sign}, \path{indepNum_compl_conflictGraph}, \path{no_conflict_triangle}, \path{not_conflict_of_row}, \path{not_conflict_of_column}, \path{SignVertex.eq_of_r_s_a}, \path{SignVertex.eq_of_r_s_b}, \path{cellVertex}, in \path{P0043/Switching.lean}, \path{B0114/InnerProduct/Lovasz.lean}
\item[\cref{lem:walsh}] \path{sum_sq_add_sum_sq_le}, \path{two_mul_le_sqrt_mul}, \path{sum_sq_character_mul}, \path{sum_character_mul_character}, \path{sum_character}, \path{sum_bitSign_mul}, \path{character_mul_character}, \path{character_mul_self}, \path{character}, in \path{B0114/InnerProduct/Character.lean}
\item[\cref{prop:theta-lower}] \path{thetaLowerMatrix}, \path{quad_thetaLowerMatrix_nonneg}, \path{thetaLowerMatrix_posSemidef}, \path{trace_thetaLowerMatrix}, \path{sum_thetaLowerMatrix}, \path{lovaszTheta_compl_conflictGraph_ge}, \path{posSemidef_of_quadratic}, \path{le_lovaszTheta}, \path{sum_signVertex}, \path{sum_rowSwapMatrix}, \path{sum_columnSwapMatrix}, \path{sum_cellSwapMatrix}, \path{rowSwapMatrix_symm}, \path{columnSwapMatrix_symm}, \path{cellSwapMatrix_symm}, \path{swapMatrices_eq_zero}, \path{two_rpow_neg_half}, \path{lowerBound_eq}, \path{card_signVertex_eq}, \path{lovaszTheta_conflictGraph_le}, \path{indepNum_conflictGraph_le}, \path{lovaszTheta_le_of_quadratic}, \path{thetaUpperMatrix_eq_one}, \path{thetaUpper_bound_eq}, \path{rowSwapMatrix}, \path{columnSwapMatrix}, \path{cellSwapMatrix}, \path{cellSum}, \path{cellSignSum}, \path{sum_sum_ite_fibre}, \path{quad_rowSwap}, \path{signValue_b}, \path{quad_columnSwap}, \path{quad_cellSwap}, \path{sum_sq_eq_cell}, \path{sum_mul_nonneg_of_posSemidef}, \path{sum_identity_sub_one_mul}, \path{sum_le_card_mul_trace}, \path{thetaUpperMatrix}, \path{quad_thetaUpperMatrix_le}, \path{sum_eq_cell}, \path{sum_sq_add_sum_sq_le}, \path{cor_conflict_indepNum_lovaszTheta}, \path{indepNum_le_lovaszTheta}, \path{sum_sum_mul_mul}, \path{two_rpow_neg_half_le}, \path{cor_lovaszTheta_lt_haemers}, \path{lovaszTheta_lt_haemers_four}, \path{bentSign}, \path{sum_bentSign}, \path{sum_innerProductSign_five}, \path{two_rpow_neg_five_half_le}, \path{haemers_ge_switched}, in \path{B0114/InnerProduct/LovaszNumber.lean}, \path{B0114/InnerProduct/Lovasz.lean}, \path{B0114/InnerProduct/Character.lean}, \path{P0043/Conflict.lean}, \path{P0043/Switching.lean}
\item[\cref{prop:capacity-lower}] \path{conflictGraph_one_compl_iso}, \path{codeEquiv}, \path{codePoint}, \path{codeIndex}, \path{codeConflict}, \path{codeConflict_iff}, \path{capacity_ge_cube_root_twelve}, \path{twelve_le_indepNum_strongPow}, \path{codeVertex}, \path{codeVertex_conflict_iff}, \path{codeVertex_injective}, \path{codeWords}, \path{codeWords_separated}, \path{shannonCapacity_term_le}, \path{SimpleGraph.circulantGraph}, in \path{P0043/Code.lean}, \path{P0043/Capacity.lean}, \path{Mathlib/Combinatorics/SimpleGraph/Circulant.lean}
\end{itemize}
\end{small}